\documentclass[reqno,12pt]{amsart}
\usepackage[margin=1.1in, footskip=1cm]{geometry}
\usepackage{amsmath, amsthm, amssymb, booktabs}
\usepackage{mathrsfs}
\usepackage{url}
\usepackage[usenames,dvipsnames]{color}
\pdfpagewidth=\paperwidth
\pdfpageheight=\paperheight

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\title[Fujita invariants of subvarieties]{Fujita invariants of subvarieties of hypersurfaces}
\author[M. Davidson]{Morley Davidson}
\address{Dept.~of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{mdavidso@kent.edu}
\author[T. D. Wooley]{Trevor D. Wooley}
\address{Dept.~of Mathematics, Purdue University, 150 N. University Street, West
Lafayette, IN 47907-2067, USA}
\email{twooley@purdue.edu}
\date{15 December 2026}

\begin{abstract}
Let $X\subset\mathbb{P}^n$ be a smooth hypersurface of degree $d\geqslant 2$ over an algebraically closed field of characteristic zero, and let $H$ be the hyperplane class. We show that every proper integral subvariety $Y$ of $X$ of positive dimension has Fujita invariant $a(Y,H)\leqslant n-d$ when $d\leqslant n/2$, and also when $X$ is general and $d\leqslant n-2$. The bound is attained by the smooth hyperplane sections of $X$, and proves a conjecture of Tanimoto in both cases. For arbitrary smooth hypersurfaces we describe the obstructions to the bound in the next two degrees beyond $n/2$. We also give versions of the bound for complete intersections, allowing a singular locus of controlled dimension, and for smooth complete intersections of arbitrary degrees we bound $a(Y,H)$ in terms of the codimension of $Y$. The proof identifies the normalisation of a minimal counterexample by means of the minimal model program, and in small codimension obtains a contradiction from the Gauss map and vanishing theorems. For general hypersurfaces in the remaining range we obtain incompatible bounds for the second Chern class of a surface section of the normalisation.
\end{abstract}

\maketitle

\section{Introduction}\label{s:intro}

Let $Y$ be an integral projective variety over an algebraically closed field of characteristic zero, and let $H$ be the class of an ample divisor on $Y$. Choose a resolution of singularities $\pi\colon\widetilde{Y}\to Y$. The \emph{Fujita invariant} of $Y$ with respect to $H$ is
\[
a(Y,H)=\inf\bigl\{t\in\mathbb{R}:K_{\widetilde{Y}}+t\pi^*H\ \text{is pseudo-effective}\bigr\}.
\]
It does not depend on the choice of the resolution; see \S\ref{s:adjoint}, and \cite[Definition~1]{HL2025} for smooth varieties. Batyrev and Manin \cite{BM1990} used this invariant in their conjectures on the number of rational points of bounded height on Fano varieties. The subvarieties $Y$ of a variety $X$ with $a(Y,H)\geqslant a(X,H)$ play a central role in Manin's conjecture and in its geometric analogue for spaces of rational curves; see \cite{LT2017}, \cite{LT2019}, \cite{HJ2017}, \cite{HL2025} and the book \cite{Tan2026}.

Now let $X\subset\mathbb{P}^n$ be a smooth hypersurface of degree $d\leqslant n$, and let $H$ be the hyperplane class. Since $K_X$ is the class of $\mathcal{O}(d-n-1)$, one has $a(X,H)=n+1-d$. Hase-Liu \cite[Conjecture~2]{HL2025} records the following conjecture of Tanimoto, from his book \cite{Tan2026}.

\begin{conjecture}[Tanimoto]\label{conj:T}
Let $X\subset\mathbb{P}^n_{\mathbb{C}}$ be a smooth hypersurface of degree $d$, and suppose either that $X$ is general and $d\leqslant n-2$, or that $d\leqslant n/2$. Then $a(Y,H)<a(X,H)$ for every proper subvariety $Y$ of $X$ of positive dimension.
\end{conjecture}

Since $-K_X$ is the class of $(n+1-d)H$, the conclusion may also be written as $a(Y,-K_X|_Y)<1$. For smooth cubic hypersurfaces with $n\geqslant 4$, and for smooth quartic hypersurfaces with $n\geqslant 6$, Lehmann and Tanimoto \cite[Examples~4.8 and~4.9]{LT2019} observe that no subvariety $Y$ of $X$ satisfies $a(Y,H)>a(X,H)$. Hase-Liu proved the conjecture for every smooth hypersurface when $n$ is exponentially large compared with $d$ \cite[Corollary~5]{HL2024}, by a circle method for spaces of maps from curves of higher genus. He also proved it for Fermat hypersurfaces, and for the generic fibre of the universal family of hypersurfaces of degree $d$, when $d\geqslant 5$ and $n\geqslant 4d-6$ \cite[Proposition~11]{HL2025}. In the same range he showed that general and Fermat hypersurfaces admit no accumulating maps \cite[Theorem~4]{HL2025}, which are generically finite morphisms to $X$ of a kind defined in \cite[Definition~3]{HL2025}. Jovinelly, Lehmann and Riedl \cite[Theorem~1.9]{JLR2026} have proved the first case of the conjecture, for general hypersurfaces of degree at most $n-2$. We prove a stronger bound in both cases.

\begin{theorem}\label{thm:main}
Let $X\subset\mathbb{P}^n$ be a smooth hypersurface of degree $d$ over an algebraically closed field of characteristic zero, and suppose that $2\leqslant d\leqslant n/2$. Then every integral closed subvariety $Y$ of $X$ with $0<\dim Y<n-1$ satisfies
\[
a(Y,H)\leqslant n-d=a(X,H)-1.
\]
\end{theorem}

The bound of Theorem~\ref{thm:main} is stronger than the strict inequality, because Fujita invariants need not be integers. For example, the Veronese surface in $\mathbb{P}^5$, whose canonical class is $-3/2$ times its hyperplane class, has Fujita invariant $3/2$. For cubic and quartic hypersurfaces with $n\geqslant 2d$, Theorem~\ref{thm:main} improves the inequality $a(Y,H)\leqslant a(X,H)$ of \cite[Examples~4.8 and~4.9]{LT2019} to $a(Y,H)\leqslant a(X,H)-1$.

The bound of Theorem~\ref{thm:main} is attained for all values of $n$ and $d$ to which the theorem applies. Indeed, by the theorem of Bertini the hypersurface $X$ has smooth hyperplane sections, and such a section $Y$ is an irreducible hypersurface of degree $d$ in $\mathbb{P}^{n-1}$, so that $K_Y$ is the class of $\mathcal{O}(d-n)$ and $a(Y,H)=n-d$. When $n$ is even and $d=n/2$ the bound is attained also by linear subspaces of the Fermat hypersurface; see Example~\ref{ex:fermat}.

\begin{theorem}\label{thm:next}
Let $X\subset\mathbb{P}^n$ be a smooth hypersurface of degree $d$ over an algebraically closed field of characteristic zero, where $2\leqslant d\leqslant n-2$ and $d\leqslant\lfloor n/2\rfloor+1$. Suppose that $X$ contains no linear subspace of dimension $n-d$. Then every integral closed subvariety $Y$ of $X$ with $0<\dim Y<n-1$ satisfies $a(Y,H)\leqslant n-d$.
\end{theorem}

When $d\leqslant n/2$ a smooth hypersurface contains no linear subspace of dimension $n-d$, by Lemma~\ref{lem:linear}, and so Theorem~\ref{thm:next} contains Theorem~\ref{thm:main}. At the degree $\lfloor n/2\rfloor+1$ the hypothesis on linear subspaces cannot be omitted for any $n\geqslant 5$. Indeed, the Fermat hypersurface $X$ of this degree contains a linear subspace $\Lambda$ of dimension $n-d$, and $a(\Lambda,H)=n+1-d=a(X,H)$; see Example~\ref{ex:fermat}. For instance, the Fermat cubic hypersurface in $\mathbb{P}^5$ contains a plane. Without the hypothesis, the proof shows that every subvariety $Y$ of $X$ with $a(Y,H)>n-d$ contains a linear subspace of dimension $n-d$ (Remark~\ref{rem:planes}). For a general hypersurface the hypothesis holds, and we can dispense with the condition $d\leqslant\lfloor n/2\rfloor+1$ altogether.

\begin{theorem}\label{fu:main}\label{cor:general}
Let $X\subset\mathbb{P}^n$ be a general hypersurface of degree $d$ over an algebraically closed field of characteristic zero, and suppose that $2\leqslant d\leqslant n-2$. Then every integral closed subvariety $Y$ of $X$ with $0<\dim Y<n-1$ satisfies
\[
 a(Y,H)\leqslant n-d=a(X,H)-1.
\]
Equality holds whenever $Y$ is a smooth hyperplane section of $X$.
\end{theorem}

Here and below a general hypersurface is one that lies in a suitable nonempty Zariski open subset of the space of all hypersurfaces of the given degree. Theorem~\ref{fu:main} sharpens the strict inequality of \cite[Theorem~1.9]{JLR2026} throughout this range. Together with Theorem~\ref{thm:main} it gives the following corollary.

\begin{corollary}\label{cor:tanimoto}
Conjecture~\ref{conj:T} holds.
\end{corollary}

The proof of Theorem~\ref{thm:next} is by induction on the dimension of $Y$. Subvarieties of small dimension that are not linear subspaces are handled by classical adjunction theory (Lemma~\ref{lem:adj}), and two steps rule out a counterexample of least dimension. The first is a reduction by the minimal model program, which applies to subvarieties of any projective space. Let $a$ be a positive integer. If the class $K_{\widetilde{Y}}+aH$ fails to be pseudo-effective for $Y$, but not for the subvarieties of $Y$ of smaller positive dimension, then the normalisation $Y^\nu$ of $Y$ is a $\mathbb{Q}$-factorial variety with klt singularities and Picard number $1$, on which $-(K_{Y^\nu}+aH)$ is ample (Proposition~\ref{prop:mmp}). The minimal model program of Birkar, Cascini, Hacon and McKernan \cite{BCHM2010} provides such a variety that is birational to $Y$, as in \cite[Proposition~4.6]{LTT2018} and \cite[Proposition~2.3]{HJ2017}, and the point of Proposition~\ref{prop:mmp} is that it may be taken to be $Y^\nu$ itself. The second step is a vanishing argument based on the Gauss map, which applies to subvarieties of any complete intersection $X$ of index $\iota$. It shows that $Y^\nu$ cannot have these properties when $a\geqslant\iota-c$, provided that the codimension $c$ of $Y$ in $X$ is less than the dimension of $Y$, and that $Y$ meets the singular locus of $X$ in codimension at least $c+2$ (Lemma~\ref{lem:gauss}). The Pl\"ucker coordinates of the tangent spaces of $Y$ give a nonzero section of a twist of the canonical sheaf of $Y^\nu$, and vanishing theorems show that no such section can exist; we describe the argument at the beginning of \S\ref{s:gauss}.

For a general hypersurface of higher degree the codimension of a minimal counterexample may be at least its dimension. We show that the normalisation of such a counterexample has terminal singularities, so that a general surface section of the normalisation is smooth. A theorem of Birkar bounds the degree of this surface in terms of the dimension of the counterexample alone. We may therefore vary the surface with the equation of the hypersurface, using a single open set of equations for all the surfaces in question. We use an argument of Beheshti and Riedl to generate a twist of the normal sheaf by global sections. This gives a lower bound for the second Chern class of the surface. We obtain a contradictory upper bound by combining Noether's formula for the surface with Clifford's theorem on a general hyperplane section of it.

Linear subspaces of $X$ of dimension at least $\iota-1$ violate the conclusion, and this is why a hypothesis on linear subspaces is needed. For a smooth hypersurface the condition $d\leqslant\lfloor n/2\rfloor+1$ ensures that a counterexample of dimension at least $\iota$ has codimension less than its dimension. The argument gives the following theorem on complete intersections.

\begin{theorem}\label{thm:ci}
Let $G_1,\dots,G_m$ be forms in $N+1$ variables, of degrees $e_1,\dots,e_m\geqslant 1$, over an algebraically closed field of characteristic zero. Suppose that their common zero set $X$ in $\mathbb{P}^N$ is an integral complete intersection of dimension $N-m$, and let $\Sigma$ be the set of the points of $X$ at which the gradients of $G_1,\dots,G_m$ are linearly dependent. Put $\iota=N+1-(e_1+\dots+e_m)$ and $a=\iota-1$. Suppose that $a\geqslant 1$, that $X$ contains no linear subspace of dimension $a$, that $2a\geqslant N-m-1$, and that $\Sigma$ is either empty or of dimension at most $2a-N+m$. Then every integral closed subvariety $Y$ of $X$ with $0<\dim Y<N-m$ satisfies $a(Y,H)\leqslant\iota-1$.
\end{theorem}

The condition on $\Sigma$ and the inequality $2a\geqslant N-m-1$ ensure that Lemma~\ref{lem:gauss} applies to every counterexample of dimension greater than $a$ all of whose proper subvarieties satisfy the conclusion. In \cite[\S7]{DWweyl} we apply Theorem~\ref{thm:ci} to complete intersections defined by diagonal forms, in connection with Weyl's inequality, and there the set $\Sigma$ is not empty in general. The resulting estimates for Weyl sums with multipliers are used in \cite{DWfrac} to study small fractional parts of $\alpha n^k$. For smooth complete intersections we obtain the following extension of Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:ci}
Let $X\subset\mathbb{P}^N$ be a smooth complete intersection, over an algebraically closed field of characteristic zero, of forms of degrees $e_1,\dots,e_m$, each at least $2$. Put $e=e_1+\dots+e_m$ and $\iota=N+1-e$. If $Y$ is an integral closed subvariety of $X$ with $0<\dim Y<N-m$, then
\[
 a(Y,H)\leqslant\max\bigl\{\iota-\operatorname{codim}_X Y,\ \lfloor(N-m)/2\rfloor+1\bigr\}.
\]
In particular, every such $Y$ satisfies $a(Y,H)\leqslant\iota-1=a(X,H)-1$ when $2e\leqslant N+m-1$.
\end{corollary}

When $m=1$ the last assertion is Theorem~\ref{thm:main}, and Theorem~\ref{thm:next} is the case of Theorem~\ref{thm:ci} in which $m=1$ and $X$ is smooth. The corollary follows from Lemma~\ref{lem:codim}, a form of Theorem~\ref{thm:ci} that takes account of the codimension of $Y$ in $X$. For a smooth hypersurface $X\subset\mathbb{P}^n$ of degree $d\geqslant 2$ the bound is the larger of $a(X,H)-\operatorname{codim}_X Y$ and $\lceil n/2\rceil$, and it is best possible. Indeed, the linear subspaces of dimension $\lfloor(n-1)/2\rfloor$ of the Fermat hypersurface in Example~\ref{ex:fermat} attain it in every degree, and the smooth linear sections of $X$ attain it whenever the first term is the larger. In particular, a smooth hypersurface of degree $d\leqslant\lfloor n/2\rfloor+1$ has no subvariety $Y$ with $a(Y,H)>a(X,H)$, since then $\lceil n/2\rceil\leqslant n+1-d$. For cubic and quartic hypersurfaces this range is precisely that of the examples of Lehmann and Tanimoto mentioned above, namely $n\geqslant 4$ and $n\geqslant 6$, respectively.

For an arbitrary smooth hypersurface the exclusion of linear subspaces in Theorem~\ref{thm:next} no longer suffices when the degree is increased by one. We call a linear projection \emph{admissible} if its centre is disjoint from the variety being projected and it maps this variety birationally onto its image. We include linear embeddings among the admissible projections. All these morphisms are finite on the variety since the pull-back of the hyperplane class is ample.

\begin{theorem}\label{fu:obstruction}
Let $X\subset\mathbb{P}^n$ be a smooth hypersurface of degree $d=\lfloor n/2\rfloor+2$ over an algebraically closed field of characteristic zero, and put $a=n-d$ and $r=a+1$. Suppose further that $a\geqslant 2$. Then the inequality $a(Y,H)\leqslant a$ holds for every integral closed subvariety $Y$ of $X$ with $0<\dim Y<n-1$ if and only if $X$ contains none of the following subvarieties.
\begin{enumerate}
\item an $a$-plane,
\item an integral $r$-dimensional quadric in its linear span,
\item an admissible projection of the $r$-dimensional cone over the Veronese surface $v_2(\mathbb{P}^2)$ with vertex $\mathbb{P}^{r-3}$.
\end{enumerate}
For every pair $(n,d)$ in this statement there exist smooth $X$ containing a smooth quadric as in \textup{(2)} but no $a$-plane.
\end{theorem}

We give two further consequences of the argument with surface sections for general complete intersections. The first concerns the intersection of a quadric and a hypersurface.

\begin{theorem}\label{fu:two}
Let $X\subset\mathbb{P}^N$ be a general intersection of a quadric and a hypersurface of degree $d$ over an algebraically closed field of characteristic zero, with $2\leqslant d\leqslant N-4$. If $(N,d)\ne(6,2)$, then every integral closed subvariety $Y$ of $X$ with $0<\dim Y<N-2$ satisfies
\[
 a(Y,H)\leqslant N-d-2=a(X,H)-1.
\]
When $(N,d)=(6,2)$ a general intersection contains a plane, and the asserted bound fails.
\end{theorem}

For our last result let $X\subset\mathbb{P}^N$ be a general complete intersection over an algebraically closed field of characteristic zero, of degrees $e_1,\ldots,e_m$, all at least two, where $e_1=d$. We distinguish the first equation from the others and write
\[
 p=\sum_{j=2}^m(e_j-1),\qquad q=N-\sum_{j=1}^m e_j,
 \qquad P=\sum_{i<j}(e_i-1)(e_j-1).
\]
Thus $X$ has dimension $d+p+q-1$, and in the range of the theorem one has $a(X,H)=q+1$. As before, the assertion for a general complete intersection holds on a nonempty Zariski open subset of the space of tuples of defining forms.

\begin{theorem}\label{fu:asymptotic}
Let $b\geqslant 1$ and $p\geqslant 0$ be fixed integers, and suppose that $q\geqslant b+1$. Then for $N$ sufficiently large in terms of $b$ and $p$, every integral closed subvariety $Y$ of $X$ of positive dimension and of codimension at least $b$ satisfies
\[
 a(Y,H)\leqslant q+1-b .
\]
In particular, for fixed $q\geqslant 2$ and $p\geqslant 0$, and all sufficiently large $d$, a general such $X$ satisfies
\[
 a(Y,H)\leqslant \max\{2,q+1-\operatorname{codim}_X Y\}
\]
for every proper integral closed subvariety $Y$ of $X$ of positive dimension.
\end{theorem}

When $p=0$ we obtain an estimate for subvarieties of a general hypersurface that takes account of their codimension. In the general case, the smooth linear sections of $X$ of codimension $b$ attain the first bound of Theorem~\ref{fu:asymptotic}, by adjunction. The constant $2$ in the second bound is necessary, since through each point of $X$ there passes a line on $X$. Indeed, on the space $\mathbb{P}^{N-1}$ of directions at the point, the condition that the line lie on $X$ imposes at most $\sum e_i=N-q$ homogeneous equations of positive degree. Since $q\geqslant 2$ these equations have a common zero.

We collect facts about adjoint classes, Fujita invariants and linear subspaces in \S\ref{s:adjoint}, and give the arguments with the minimal model program and the Gauss map in \S\S\ref{s:mmp} and~\ref{s:gauss}, respectively. In \S\ref{s:proofs} we deduce the results for complete intersections with controlled singular locus and for smooth hypersurfaces of low degree. We prove Theorem~\ref{fu:main} in \S\ref{sec:fu} and Theorem~\ref{fu:obstruction} in \S\ref{sec:special}, reserving \S\ref{sec:fuextra} for the proofs of Theorems~\ref{fu:two} and~\ref{fu:asymptotic}. None of our results depends on the Bombieri--Lang conjecture, which is used in \cite{DWweyl}.

Work on this paper was conducted while the second author was supported by National Science Foundation grant \mbox{DMS-2502625}.

\section{Adjoint classes and Fujita invariants}\label{s:adjoint}

Throughout, varieties are over an algebraically closed field of characteristic zero. By the Lefschetz principle we may, and in \S\S\ref{s:mmp} and \ref{s:gauss} we do, suppose that this field is the complex field. A property holds for \emph{general} choices of hyperplanes, or of other data parametrised by a variety, if it holds for all the choices in a nonempty Zariski open subset of the parameter variety.

Let $Y$ be an integral closed subvariety of $\mathbb{P}^N$. Choose a resolution of singularities $\pi\colon\widetilde{Y}\to Y$, and write $H$ for the pull-back to $\widetilde{Y}$ of the hyperplane class. For an integer $a$ put
\[
\gamma_a(Y)=h^0\bigl(\widetilde{Y},\mathcal{O}(K_{\widetilde{Y}}+aH)\bigr).
\]
This number does not depend on the resolution, because the direct image of the canonical sheaf under a birational morphism of smooth projective varieties is the canonical sheaf. A class in the real N\'eron--Severi space of a smooth projective variety is \emph{pseudo-effective} if it lies in the closure of the cone spanned by the classes of effective divisors \cite[Definition~2.2.25]{Laz2004}. For a real number $t$, whether the class $K_{\widetilde{Y}}+tH$ is pseudo-effective does not depend on the resolution. Indeed, any two resolutions are dominated by a third, and if $\mu\colon\widetilde{Y}'\to\widetilde{Y}$ is a birational morphism of smooth projective varieties, then $K_{\widetilde{Y}'}+t\mu^*H$ is the sum of $\mu^*(K_{\widetilde{Y}}+tH)$ and of an effective divisor that $\mu$ contracts, while its direct image under $\mu$ is $K_{\widetilde{Y}}+tH$. Pull-backs under surjective morphisms, and direct images under birational morphisms, of pseudo-effective classes are pseudo-effective. If $\gamma_a(Y)>0$ then $K_{\widetilde{Y}}+aH$ is pseudo-effective.

The Fujita invariant $a(Y,H)$ is the infimum of the real numbers $t$ for which $K_{\widetilde{Y}}+tH$ is pseudo-effective. Suppose that $Y$ has positive dimension. The curves cut out on $\widetilde{Y}$ by general complete intersections of members of the linear system of $H$ cover $\widetilde{Y}$, and they have positive degree with respect to $H$. A pseudo-effective class has nonnegative intersection number with a general member of a family of curves that covers the variety. So the class $K_{\widetilde{Y}}+tH$ is not pseudo-effective when $t$ is sufficiently small, and since $H$ is big, it is big when $t$ is sufficiently large. Hence $a(Y,H)$ is a real number. The pseudo-effective cone is closed and $H$ is nef, and so the class $K_{\widetilde{Y}}+tH$ is pseudo-effective exactly when $t\geqslant a(Y,H)$. For a linear subspace $\Lambda$ of dimension $r$ the class $K_\Lambda+tH$ is $t-r-1$ times the hyperplane class, so that $a(\Lambda,H)=r+1$. If $X$ is a smooth complete intersection of forms of degrees $e_1,\dots,e_m$ in $\mathbb{P}^N$, then $K_X$ is the class of $\mathcal{O}(e_1+\dots+e_m-N-1)$, and so $a(X,H)=N+1-(e_1+\dots+e_m)$, which is the index of $X$ with respect to $H$. Finally, for a positive real number $\lambda$ one has $a(Y,\lambda H)=a(Y,H)/\lambda$.

The Fujita invariant does not change under an extension of algebraically closed fields, and this justifies the use of the Lefschetz principle above. Indeed, a resolution remains a resolution after such an extension. Moreover, if $A$ is an ample divisor, then a class $D$ is pseudo-effective exactly when $D+\varepsilon A$ is big for every rational number $\varepsilon>0$ \cite[Theorem~2.2.26]{Laz2004}. When $D$ and $A$ are $\mathbb{Q}$-divisors defined over the smaller field, the bigness of $D+\varepsilon A$ is not affected by the extension, since the dimensions of the spaces of global sections of its multiples are not. It suffices to consider the classes $K_{\widetilde{Y}}+tH$ with $t$ rational, since $a(Y,H)$ is the infimum of the rational numbers $t$ for which this class is pseudo-effective.

The following lemma belongs to classical adjunction theory. We include a proof, since we need it for singular varieties and in the form stated.

\begin{lemma}\label{lem:adj}
Let $Y$ be an integral closed subvariety of $\mathbb{P}^N$ of dimension $r\geqslant 1$. If $Y$ is not a linear subspace, then $\gamma_r(Y)>0$.
\end{lemma}

\begin{proof}
The class $H$ is base point free, and it is nef and big because $\pi$ is birational. For $1\leqslant i\leqslant r$ let $Y_i$ be the intersection of $r-i$ general members of the linear system on $\widetilde{Y}$ that is cut out by the hyperplanes, so that $Y_r=\widetilde{Y}$. By the theorems of Bertini \cite[Th\'eor\`eme~6.3]{Jou1983}, each $Y_i$ is smooth and irreducible of dimension $i$. Write $C$ for the curve $Y_1$, let $g$ be its genus, and let $\delta$ be the degree of $Y$, which is the degree of $H$ on $C$. The restriction of $H$ to each $Y_i$ is base point free, and it is big because its self-intersection number is $\delta$. By adjunction the canonical class of $Y_i$ is the restriction of $K_{Y_{i+1}}+H$. So for $1\leqslant i<r$ and every integer $b$ there is an exact sequence
\[
0\to\mathcal{O}_{Y_{i+1}}(K_{Y_{i+1}}+bH)\to\mathcal{O}_{Y_{i+1}}(K_{Y_{i+1}}+(b+1)H)\to\mathcal{O}_{Y_i}(K_{Y_i}+bH)\to 0.
\]
When $b\geqslant 1$ the first cohomology group of the sheaf on the left vanishes, by the theorem of Kawamata and Viehweg \cite[Theorem~4.3.1]{Laz2004}. Hence
\begin{equation}\label{chain}
h^0\bigl(Y_{i+1},K_{Y_{i+1}}+(b+1)H\bigr)\geqslant h^0\bigl(Y_i,K_{Y_i}+bH\bigr)\quad(b\geqslant 1).
\end{equation}

Applying \eqref{chain} with $b=i$ for each $i$ from $r-1$ down to $1$, we find that $\gamma_r(Y)$ is at least $h^0(C,K_C+H)$. By the theorem of Riemann and Roch this number is $g-1+\delta$, since $h^0(C,-H)=0$. It is positive unless $g=0$ and $\delta=1$, and a variety of degree $1$ is a linear subspace.
\end{proof}

For a subvariety $Y$ of positive dimension that is not a linear subspace, the lemma shows that $a(Y,H)\leqslant\dim Y$.

\begin{lemma}\label{lem:linear}
Let $G_1,\dots,G_m$ be forms in $N+1$ variables, of degrees $e_1,\dots,e_m\geqslant 1$, at least one of which is at least $2$, and let $X$ be their common zero set in $\mathbb{P}^N$. Let $\Sigma$ be the set of the points of $X$ at which the gradients of $G_1,\dots,G_m$ are linearly dependent. If $\Lambda$ is a linear subspace of $\mathbb{P}^N$ that is contained in $X$ and does not meet $\Sigma$, then $2\dim\Lambda\leqslant N-m$.
\end{lemma}

\begin{proof}
Write $\mathbb{V}$ for the vector space of dimension $N+1$ whose projective space is $\mathbb{P}^N$, and $\mathbb{V}^\vee$ for its dual. Let $\Pi$ be the linear subspace of $\mathbb{V}$ that corresponds to $\Lambda$, and let $p$ be its dimension, so that $\Lambda$ has dimension $p-1$. Let $\Pi^\perp$ be the subspace of $\mathbb{V}^\vee$ formed by the linear forms that vanish on $\Pi$, which has dimension $N+1-p$. For $1\leqslant j\leqslant m$ and $\mathbf{z}\in\Pi$, the gradient $\nabla G_j(\mathbf{z})$ lies in $\Pi^\perp$. Indeed, for $\mathbf{v}\in\Pi$ the polynomial $G_j(\mathbf{z}+\tau\mathbf{v})$ in $\tau$ vanishes identically, and its derivative at $\tau=0$ is $\nabla G_j(\mathbf{z})\cdot\mathbf{v}$. The entries of $\nabla G_j$ are forms of degree $e_j-1$. So the gradients define a homomorphism of vector bundles
\[
\phi\colon\bigoplus_{j=1}^m\mathcal{O}_\Lambda(1-e_j)\to\Pi^\perp\otimes\mathcal{O}_\Lambda
\]
that is injective on every fibre, because $\Lambda$ does not meet $\Sigma$. Its cokernel $\mathcal{Q}$ is therefore a vector bundle on $\Lambda$ of rank $N+1-p-m$. Let $h$ be the hyperplane class of $\Lambda$, so that the Chow ring of $\Lambda$ is $\mathbb{Z}[h]/(h^p)$. By the Whitney formula the total Chern class of $\mathcal{Q}$ is
\[
c(\mathcal{Q})=\prod_{j=1}^m\bigl(1-(e_j-1)h\bigr)^{-1}=\sum_{i=0}^{p-1}\sigma_ih^i,
\]
where $\sigma_i$ is the sum of all the monomials of degree $i$ in the numbers $e_1-1,\dots,e_m-1$. These numbers are nonnegative and one of them is positive, so that $\sigma_i>0$ for every $i$. In particular $c_{p-1}(\mathcal{Q})$ is not zero. The Chern classes of a vector bundle vanish in degrees larger than its rank, and so $p-1\leqslant N+1-p-m$, as asserted.
\end{proof}

For a smooth hypersurface of degree at least $2$ in $\mathbb{P}^n$ the set $\Sigma$ is empty, and the lemma recovers the classical fact that its linear subspaces have dimension at most $(n-1)/2$.

\begin{lemma}\label{lem:incidence}
Let $n$ and $d$ be integers with $d\geqslant 3$ and $n-d\geqslant 2$. Then the hypersurfaces of degree $d$ in $\mathbb{P}^n$ that contain a linear subspace of dimension $n-d$ form a proper closed subset of the projective space of all hypersurfaces of degree $d$.
\end{lemma}

\begin{proof}
Put $A=n-d$ and $M=\binom{n+d}{d}-1$, and let $\mathbb{G}$ be the Grassmannian of the linear subspaces of $\mathbb{P}^n$ of dimension $A$. Its dimension is $(A+1)(n-A)$, which is $(A+1)d$. Let $\mathcal{I}$ be the closed subset of $\mathbb{G}\times\mathbb{P}^M$ formed by the pairs $(\Lambda,X)$ in which $\Lambda$ is contained in the hypersurface $X$. The restriction of the forms of degree $d$ on $\mathbb{P}^n$ to a linear subspace $\Lambda$ of dimension $A$ is surjective onto the space of the forms of degree $d$ on $\Lambda$, which has dimension $\binom{A+d}{A}$. So the fibre of $\mathcal{I}$ over each point of $\mathbb{G}$ is a linear subspace of $\mathbb{P}^M$ of codimension $\binom{A+d}{A}$, and
\[
\dim\mathcal{I}-M=(A+1)d-\binom{A+d}{A}.
\]
We claim that this number is negative. When $A=2$ it is $3d-\frac12(d+1)(d+2)$, which is $-\frac12(d-1)(d-2)$, and this is negative because $d\geqslant 3$. If the claim holds for $A$, then
\[
\binom{A+1+d}{A+1}=\frac{A+1+d}{A+1}\binom{A+d}{A}>(A+1+d)d>(A+2)d,
\]
and so it holds for $A+1$. This proves the claim. The projection of $\mathcal{I}$ to $\mathbb{P}^M$ is a closed map, and its image is therefore a closed subset of dimension less than $M$. This image is the set of the hypersurfaces that contain a linear subspace of dimension $A$.
\end{proof}

\section{A reduction by the minimal model program}\label{s:mmp}

For an integral closed subvariety $Y$ of $\mathbb{P}^N$ we write $Y^\nu$ for its normalisation and $\eta\colon Y^\nu\to Y$ for the normalisation morphism, and we denote the pull-back of the hyperplane class to $Y^\nu$ also by $H$. It is the class of an ample Cartier divisor, because $\eta$ is finite. Singularities of pairs are as in \cite[\S2.3]{KM1998}, and klt stands for Kawamata log terminal.

\begin{proposition}\label{prop:mmp}
Let $Y$ be an integral closed subvariety of $\mathbb{P}^N$ of dimension $r\geqslant 2$, and let $a$ be a positive integer. Suppose that the class $K_{\widetilde{V}}+aH$ is pseudo-effective for every integral closed subvariety $V$ of $Y$ whose dimension is positive and less than $r$. If the class $K_{\widetilde{Y}}+aH$ is not pseudo-effective, then the normalisation $Y^\nu$ is $\mathbb{Q}$-factorial with klt singularities, its Picard number is $1$, and the class $-(K_{Y^\nu}+aH)$ is ample.
\end{proposition}

\begin{proof}
We begin with a consequence of the hypothesis on the subvarieties $V$.

\emph{Claim.} There is no normal projective variety $F$ of positive dimension with the following three properties. First, there are an effective $\mathbb{Q}$-divisor $\Delta_F$ on $F$ such that $K_F+\Delta_F$ is $\mathbb{Q}$-Cartier, and a $\mathbb{Q}$-Cartier $\mathbb{Q}$-divisor $A$ on $F$ such that the class $-(K_F+\Delta_F+aA)$ is ample. Secondly, there is a rational map $\psi$ from $F$ to $Y$ that is generically finite onto its image $V$, and the dimension of $V$ is less than $r$. Thirdly, there are a birational morphism $\mu\colon\widetilde{F}\to F$ from a smooth projective variety, such that $\psi\circ\mu$ is a morphism, and an effective divisor $B$ on $\widetilde{F}$ such that $\mu^*A$ is numerically equivalent to $(\psi\circ\mu)^*H+B$.

Suppose that $F$ is such a variety. Since $F$ is normal, its singular locus has codimension at least $2$, and by Zariski's main theorem so does the set over which $\mu$ is not an isomorphism. Let $C$ be a general curve on $F$ that is a complete intersection of very ample divisors. It avoids these two sets, and it is not contained in the support of $\Delta_F$. Since $C$ lies in the smooth locus of $F$, on which every Weil divisor is Cartier, the intersection numbers of $K_F$ and of $\Delta_F$ with $C$ are defined, and $\Delta_F\cdot C\geqslant 0$. Hence $(K_F+aA)\cdot C$ is at most $(K_F+\Delta_F+aA)\cdot C$, which is negative, and the strict transform $\widetilde{C}$ of $C$ satisfies $(K_{\widetilde{F}}+a\mu^*A)\cdot\widetilde{C}<0$. These strict transforms sweep out a dense open subset of $\widetilde{F}$, and a pseudo-effective class has nonnegative intersection number with a general member of a family of curves that covers the variety. So the class $K_{\widetilde{F}}+a\mu^*A$ is not pseudo-effective, and neither is the class of $K_{\widetilde{F}}+a(\psi\circ\mu)^*H$, to which it is equal up to the effective class~of~$aB$.

Let $\widetilde{V}\to V$ be a resolution of singularities. We may replace $\widetilde{F}$ by a blow-up, since this does not affect the properties used so far, as in \S\ref{s:adjoint}. So we may suppose that $\psi\circ\mu$ is the composite of the resolution with a generically finite surjective morphism $\phi\colon\widetilde{F}\to\widetilde{V}$. Then $K_{\widetilde{F}}=\phi^*K_{\widetilde{V}}+R$ for an effective divisor $R$. By hypothesis the class $K_{\widetilde{V}}+aH$ is pseudo-effective, so its pull-back under $\phi$ is pseudo-effective, and adding $R$ we find that the class of $K_{\widetilde{F}}+a(\psi\circ\mu)^*H$ is pseudo-effective. This contradiction proves the claim.

Let $\pi\colon\widetilde{Y}\to Y$ be a resolution of singularities. It factors through $Y^\nu$, because $\widetilde{Y}$ is normal, and we fix a Cartier divisor in the class of $\pi^*\mathcal{O}(1)$, which we also denote by $H$. Choose an integer $k>a$ and general members $S_1,\dots,S_k$ of the linear system $|H|$, which is base point free, and put $H'=(S_1+\dots+S_k)/k$. By the theorems of Bertini the divisor $S_1+\dots+S_k$ is reduced with simple normal crossings, so the pair $(\widetilde{Y},aH')$ is klt \cite[Corollary~2.31]{KM1998}. The divisor $K_{\widetilde{Y}}+aH'$ is $\mathbb{Q}$-linearly equivalent to $K_{\widetilde{Y}}+aH$, which is not pseudo-effective. By \cite[Corollary~1.3.3]{BCHM2010}, which is Corollary~1.3.2 in the arXiv version math/0610203v2 of that work, we may run a minimal model program for this divisor that ends with a Mori fibre space.

We obtain birational maps $\psi_i$ from $Y_i$ to $Y_{i+1}$ for $0\leqslant i<l$, where $Y_0=\widetilde{Y}$, and a morphism $\varphi$ from $Y_l$ onto a normal variety $Z$ of dimension less than $r$, with the following properties. Each $Y_i$ is projective and $\mathbb{Q}$-factorial, and the pair $(Y_i,aH_i')$ is klt, where $H_i'$ is the direct image of $H'$. Each $\psi_i$ is either the contraction of an extremal ray $R_i$ on which $K_{Y_i}+aH_i'$ is negative, whose exceptional locus is a divisor and whose relative Picard number is $1$, or the flip of the contraction of such a ray whose exceptional locus has codimension at least $2$. Finally, the relative Picard number of $\varphi$ is $1$, and $-(K_{Y_l}+aH_l')$ is ample over $Z$.

For each $i$ let $H_i$ be the direct image on $Y_i$ of the divisor $H$. It is $\mathbb{Q}$-Cartier, and $H_i'$ is $\mathbb{Q}$-linearly equivalent to it. Let $\Gamma_i$ be a resolution of singularities of the closure of the graph of the birational map from $\widetilde{Y}$ to $Y_i$, with the projections $p_i\colon\Gamma_i\to Y_i$ and $q_i\colon\Gamma_i\to\widetilde{Y}$. The divisor $B_i=p_i^*H_i-q_i^*H$ has direct image $0$ on $Y_i$, and $-B_i$ is nef over $Y_i$ because $q_i^*H$ is nef. By the negativity lemma \cite[Lemma~3.39]{KM1998} the divisor $B_i$ is effective, and it is contracted by $p_i$.

\emph{The base $Z$ is a point.} Suppose not, and let $F$ be a general fibre of $\varphi$. It is a normal projective variety, whose dimension is positive and less than $r$, and its canonical class is the restriction of $K_{Y_l}$. So the class $-(K_F+aA)$ is ample, where $A$ is the restriction of $H_l$. The composite of the birational map from $Y_l$ to $\widetilde{Y}$ with $\pi$ is an isomorphism over a dense open subset of $Y_l$, and $F$ meets this subset. So it restricts to a birational map $\psi$ from $F$ onto a closed subvariety $V$ of $Y$ whose dimension is less than $r$.

Since $B_l$ is effective and contracted by $p_l$, the set $p_l(\mathrm{Supp}\,B_l)$ has codimension at least $2$ in $Y_l$, and so does the set over which $p_l$ is not an isomorphism. As $F$ is a general fibre, it is contained in neither of these sets. So $F$ has a strict transform in $\Gamma_l$, and this strict transform is not contained in the support of $B_l$. Let $\widetilde{F}$ be a resolution of it, and let $\mu$ be the induced morphism to $F$. Then $\psi\circ\mu$ is a morphism, and $\mu^*A$ is numerically equivalent to the sum of $(\psi\circ\mu)^*H$ and the pull-back of $B_l$ to $\widetilde{F}$, which is effective. So $F$ violates the claim, with $\Delta_F=0$.

\emph{The divisors that the program contracts are exceptional for $\pi$.} Suppose that $\psi_i$ is the contraction of $R_i$, that $E$ is a prime divisor on $Y_i$ contained in its exceptional locus, and that the strict transform $\widetilde{E}$ of $E$ on $\widetilde{Y}$ is mapped by $\pi$ onto a subvariety $\pi(\widetilde{E})$ of $Y$ of dimension $r-1$. The divisor $E$ is effective, nonzero and contracted by $\psi_i$, so by the negativity lemma it is not nef over $Y_{i+1}$. As the relative Picard number of $\psi_i$ is $1$, the class $-E$ is ample over $Y_{i+1}$, and so is $-(K_{Y_i}+aH_i')$. Hence the divisor
\[
-(K_{Y_i}+E+aH_i)\sim_{\mathbb{Q}}-(K_{Y_i}+aH_i')+(-E)
\]
is ample over $Y_{i+1}$.

Let $E^\nu$ be the normalisation of $E$. The induced morphism from $E^\nu$ to $\psi_i(E)$ need not be smooth. However, after replacing $\psi_i(E)$ by a smooth dense open subset, we may suppose by generic flatness that this morphism is flat. Its generic fibre is normal, being a localisation of the normal variety $E^\nu$, and since the characteristic is zero it is geometrically normal. The points of the base over which the fibre is geometrically normal form an open set, because the morphism is proper and flat \cite[Th\'eor\`eme~12.2.4]{EGA4}, and this set contains the generic point. So after a further shrinking of the base we may suppose that all the fibres are normal. Let $F$ be an irreducible component of a general fibre. It is a normal projective variety, of positive dimension because $\psi_i$ contracts $E$, and of dimension at most $r-1$.

By adjunction \cite[\S4.1]{Kol2013} there is an effective $\mathbb{Q}$-divisor $\Delta$ on $E^\nu$, the different, such that the pull-back of $K_{Y_i}+E$ to $E^\nu$ is $\mathbb{Q}$-linearly equivalent to $K_{E^\nu}+\Delta$. We use only the effectivity of $\Delta$, and neither a bound for its coefficients nor any property of the singularities of the pair $(E^\nu,\Delta)$. The divisor $K_{E^\nu}+\Delta$ is $\mathbb{Q}$-Cartier, because $K_{Y_i}+E$ is $\mathbb{Q}$-Cartier on the $\mathbb{Q}$-factorial variety $Y_i$, although $K_{E^\nu}$ itself need not be. We restrict this $\mathbb{Q}$-Cartier divisor to $F$. Since $F$ is a component of a general fibre, it is not contained in the support of $\Delta$, and the singular locus of $E^\nu$, which has codimension at least $2$, meets $F$ in codimension at least $2$. Indeed, the components of a proper closed subset of $E^\nu$ that dominate $\psi_i(E)$ meet a general fibre in a subset of smaller dimension, and a general fibre meets none of the other components. Let $F^\circ$ be the complement in $F$ of the singular locus of $E^\nu$. By generic smoothness, which holds in characteristic zero, after a further shrinking of the base the restriction of our morphism to the smooth locus of $E^\nu$ is a smooth morphism. Hence $F^\circ$ is smooth, and by the adjunction formula for a fibre, whose normal bundle is trivial, the canonical class of $F^\circ$ is the restriction of that of $E^\nu$. Let $\Delta_F$ be the closure in $F$ of the restriction of $\Delta$ to $F^\circ$, which is an effective $\mathbb{Q}$-divisor on $F$. Then the restriction of $K_{E^\nu}+\Delta$ to $F$ is $K_F+\Delta_F$. Indeed, this is an identity of Weil divisor classes on the normal variety $F$, and so it may be checked on $F^\circ$, whose complement in $F$ has codimension at least $2$. On $F^\circ$ it follows from the adjunction formula for the fibre. Since $F$ maps finitely into a fibre of $\psi_i$, the class $-(K_F+\Delta_F+aA)$ is ample, where $A$ is the pull-back of $H_i$, because it is the pull-back of the restriction of the divisor displayed above.

Since $F$ is a component of a general fibre, its image in $E$ is not contained in the proper closed subset over which the finite morphism from $E^\nu$ to $E$ fails to be an isomorphism. Hence $F$ maps birationally onto its image, and since $F$ is normal, it is the normalisation of this image. The birational map from $\widetilde{Y}$ to $Y_i$ is an isomorphism at the generic point of $\widetilde{E}$, and $\pi$ maps $\widetilde{E}$ onto $\pi(\widetilde{E})$ by a generically finite morphism. So the rational map from $E$ to $Y$ that these maps induce is defined and quasi-finite on a dense open subset of $E$. As $F$ is a component of a general fibre, its image in $E$ meets this subset, and hence the induced rational map $\psi$ from $F$ to $Y$ is generically finite onto its image $V$, which is a subvariety of $\pi(\widetilde{E})$. As in the previous step, a resolution of the strict transform in $\Gamma_i$ of the image of $F$, together with the pull-back of $B_i$, supplies the morphism $\mu$ and the divisor $B$ of the claim. The morphism $\mu$ to $F$ exists because $F$ is the normalisation of its image. Here we use that the set over which $p_i$ is not an isomorphism and the set $p_i(\mathrm{Supp}\,B_i)$ have codimension at least $2$ in $Y_i$, so that they meet $E$ in proper closed subsets. The images in $E$ of the general fibres cover a dense open subset of $E$, and so the image of $F$ is contained in neither of these subsets. So $F$ violates the claim.

\emph{The program ends at the normalisation of $Y$.} By the first step the variety $Y_l$ has Picard number $1$. The class $H_l$ is big, so it is ample, and $-(K_{Y_l}+aH_l)$ is ample. We identify the function fields of $Y_l$ and $Y^\nu$ with that of $Y$. The morphism from $\widetilde{Y}$ to $Y^\nu$ contracts exactly the prime divisors that are exceptional for $\pi$, and by the second step the program contracts only such divisors. So every prime divisor on $Y^\nu$ has a strict transform on $Y_l$. Write $q^\nu$ for the composite of $q_l$ with the morphism from $\widetilde{Y}$ to $Y^\nu$. Each component of $B_l$ is contracted by $p_l$, so it is not the strict transform of a prime divisor on $Y^\nu$, and it is therefore exceptional for $q^\nu$.

Choose a positive integer $j_0$ such that $j_0H_l$ is Cartier. For $j\geqslant 1$ the divisor $jj_0B_l$ is then integral and effective, and since $Y_l$ and $Y^\nu$ are normal we have
\[
 H^0\bigl(Y_l,\mathcal{O}(jj_0H_l)\bigr)
 =H^0\bigl(\Gamma_l,\mathcal{O}(jj_0q_l^*H+jj_0B_l)\bigr)
 =H^0\bigl(Y^\nu,\mathcal{O}(jj_0H)\bigr)
\]
as subspaces of the common function field. Indeed, the first equality follows from the identity $p_l^*H_l=q_l^*H+B_l$, and the second holds because $q^\nu$ maps $jj_0B_l$ to zero and $jj_0q_l^*H$ to $jj_0H$ under direct image. So $Y_l$ and $Y^\nu$ are the projective spectra of the same graded ring, and they are isomorphic. The variety $Y_l$ is $\mathbb{Q}$-factorial and klt, since $(Y_l,aH_l')$ is klt, and the proposition follows.
\end{proof}

The minimal model program has been used in related ways to study the Fujita invariants of subvarieties; see for example \cite{LT2017} and \cite{HJ2017}. In particular, \cite[Proposition~4.6]{LTT2018}, which is quoted as \cite[Proposition~2.3]{HJ2017}, shows that a smooth uniruled projective variety with a big and nef divisor is either covered by subvarieties with the same Fujita invariant, or birational to a $\mathbb{Q}$-factorial terminal Fano variety of Picard number $1$. Proposition~\ref{prop:mmp} identifies the normalisation of $Y$ itself, which is what the argument of \S\ref{s:gauss} requires, and the last step of its proof is devoted to this identification.

For the argument with surface sections we require the following additional information about the normalisation.

\begin{lemma}\label{fu:terminal}
Under the hypotheses of Proposition~\ref{prop:mmp}, suppose that $K_{\widetilde{Y}}+aH$ is not pseudo-effective. Then the normalisation $V=Y^\nu$ has terminal singularities, and the degree $H^r$ is bounded in terms of $r$ alone.
\end{lemma}

\begin{proof}
In the proof of Proposition~\ref{prop:mmp} we may take the initial smooth model to be a log resolution $p\colon\widetilde{Y}\to V$. We choose the boundary $\Delta$ on $\widetilde{Y}$ to be $a$ times the average of the pull-backs of sufficiently many general hyperplane sections. Thus on writing $\Delta_V=p_*\Delta$ we have $\Delta=p^*\Delta_V$, and $\Delta$ has no $p$-exceptional component by the general choice of the hyperplanes. As in the proof of the proposition, the pair $(\widetilde{Y},\Delta)$ is klt by Bertini.

The last step in the proof of the proposition identifies the final model of the program for $K_{\widetilde{Y}}+\Delta$ with $V$ by means of the isomorphism of their function fields. Consequently the composite birational map is $p$, and every $p$-exceptional prime is contracted at a divisorial step. Discrepancies of the pairs do not decrease along the program, and the discrepancy of each such prime increases strictly when it is contracted. Indeed, at a divisorial step the difference between the log canonical divisor and the pull-back of its pushforward is a positive multiple of the contracted divisor, by relative negativity. For flips one applies the negativity lemma on a common resolution \cite[Lemmas~3.38 and~3.39]{KM1998}.
Since the discrepancy of each of these prime divisors on the initial model is zero, it follows that the divisor
\[
 K_{\widetilde{Y}}-p^*K_V
 = K_{\widetilde{Y}}+\Delta-p^*(K_V+\Delta_V)
\]
has strictly positive coefficient at every $p$-exceptional prime divisor. Thus $V$ has terminal singularities, and in particular it is smooth in codimension two \cite[Corollary~5.18]{KM1998}.

By Proposition~\ref{prop:mmp} the Picard number of $V$ is $1$ and the divisor $-(K_V+aH)$ is ample. Hence we may write $-K_V\equiv(a+\beta)H$ with $\beta>0$, where $\equiv$ denotes numerical equivalence. The Fano variety $V$ has terminal singularities and so is $1$-log canonical. We may therefore apply Birkar's bound for anticanonical volumes \cite[Theorems~1.1 and~2.11]{Bir2021}, obtaining
\[
 H^r=\frac{(-K_V)^r}{(a+\beta)^r}\leqslant (-K_V)^r\leqslant C_r,
\]
where we have used the inequality $a\geqslant 1$ and $C_r$ depends only on $r$. We use here the numbering of the preprint arXiv:1609.05543, in which Theorem~1.1 supplies the boundedness in dimension $r-1$ required in Theorem~2.11.
\end{proof}

\section{The Gauss map}\label{s:gauss}

We keep the notation of \S\ref{s:mmp}. We first describe the argument. The Pl\"ucker coordinates of the tangent spaces of $Y$ give a nonzero section, with values in a fixed exterior power of a vector space, of a twist of the canonical sheaf $\omega$ of $Y^\nu$. Since the tangent spaces of $Y$ lie in the kernels of the gradients of the equations of $X$, this section corresponds to a section of a twist of the $c$-th exterior power of the conormal bundle, and these conormal Pl\"ucker coordinates are defined only modulo the gradients. The vanishing theorem of Kawamata and Viehweg allows us to lift them to sections of a twist of $\omega$ that is anti-ample. These sections vanish, and then so do the Pl\"ucker coordinates of the tangent spaces of $Y$, which is~impossible.

\begin{lemma}\label{lem:gauss}
Let $N$ and $m$ be positive integers, and let $G_1,\dots,G_m$ be forms in $N+1$ variables, with complex coefficients and of degrees $e_1,\dots,e_m\geqslant 1$. Let $X$ be the closed subset of $\mathbb{P}^N$ on which they vanish, put $\iota=N+1-(e_1+\dots+e_m)$, and let $\Sigma$ be the set of the points of $X$ at which the gradients of $G_1,\dots,G_m$ are linearly dependent. Let $Y$ be an integral closed subvariety of $X$ of dimension $r$, and put $c=N-m-r$. Suppose that $1\leqslant c\leqslant r-1$, and that $Y\cap\Sigma$ is either empty or of dimension at most $r-c-2$. Then it is not possible that $Y^\nu$ has klt singularities and that the class $-(K_{Y^\nu}+(\iota-c)H)$ is ample.
\end{lemma}

\begin{proof}
Suppose the contrary. Write $\omega$ for the canonical sheaf $\mathcal{O}_{Y^\nu}(K_{Y^\nu})$, and for an integer $b$ write $\omega(b)$ for $\omega\otimes\mathcal{O}(bH)$. Klt singularities are rational \cite[Theorem~5.22]{KM1998}, and rational singularities are Cohen--Macaulay \cite[Theorem~5.10]{KM1998}. So $Y^\nu$ is Cohen--Macaulay, and $\omega$ is its dualising sheaf.

Let $b\leqslant\iota-c$ be an integer. The divisor $-bH-K_{Y^\nu}$ is the sum of the ample divisor $-(K_{Y^\nu}+(\iota-c)H)$ and of the nef divisor $(\iota-c-b)H$, so it is ample. By the Kawamata--Viehweg vanishing theorem for klt varieties \cite[Theorem~1-2-5]{KMM1987}, the group $H^p(Y^\nu,\mathcal{O}(-bH))$ vanishes for $p\geqslant 1$. By Serre duality \cite[Corollary~III.7.7]{Har1977} it is dual to $H^{r-p}(Y^\nu,\omega(b))$. Hence
\begin{equation}\label{vanish}
H^q(Y^\nu,\omega(b))=0\quad\text{for }0\leqslant q\leqslant r-1\text{ and }b\leqslant\iota-c.
\end{equation}
Let $U$ be the set of the points of $Y^\nu$ that $\eta$ does not map into $\Sigma$, and let $Z_\Sigma$ be its complement. Since $\eta$ is finite, the codimension of $Z_\Sigma$ in $Y^\nu$ is at least $c+2$. The sheaf $\omega(b)$ is Cohen--Macaulay of dimension $r$, so its depth at each point of $Z_\Sigma$ is at least $c+2$, and its local cohomology sheaves with supports in $Z_\Sigma$ vanish in degrees less than $c+2$ \cite[Theorem~3.8]{Har1967}. By the spectral sequence that passes from these sheaves to the cohomology groups of $Y^\nu$ with supports in $Z_\Sigma$, the latter groups also vanish in degrees less than $c+2$. The exact sequence that relates the cohomology of $Y^\nu$, the cohomology of $U$ and the cohomology with supports in $Z_\Sigma$, together with \eqref{vanish}, now shows that
\begin{equation}\label{vanishU}
H^q(U,\omega(b))=0\quad\text{for }0\leqslant q\leqslant c\text{ and }b\leqslant\iota-c.
\end{equation}
Here we have used the inequality $c\leqslant r-1$.

Write $\mathbb{V}$ for the space $\mathbb{C}^{N+1}$ and $\mathbb{V}^\vee$ for its dual, and let $Y^\circ$ be the smooth locus of $Y^\nu$. On $\mathbb{P}^N$ the Euler sequence gives an exact sequence
\[
0\to\mathcal{O}(-1)\to\mathbb{V}\otimes\mathcal{O}\to T_{\mathbb{P}^N}(-1)\to 0.
\]
Let $f$ be the composite of $\eta$ with the inclusion of $Y$ in $\mathbb{P}^N$. The pull-back of this sequence by $f$, together with the differential of $f$, defines on $Y^\circ$ a vector bundle $\widehat{T}$ of rank $r+1$, which is an extension of $T_{Y^\circ}(-H)$ by $\mathcal{O}(-H)$, and a homomorphism from $\widehat{T}$ to $\mathbb{V}\otimes\mathcal{O}$. At a point at which $f$ is an immersion, the image of the fibre of $\widehat{T}$ is the linear subspace of $\mathbb{V}$ that corresponds to the tangent space of $Y$ at the image point. The determinant of $\widehat{T}$ is the dual of $\omega(r+1)$. So the $(r+1)$-th exterior power of the homomorphism is a section $\Theta$ of $\Lambda^{r+1}\mathbb{V}\otimes\omega(r+1)$ over $Y^\circ$, which is not zero because $f$ is an immersion at the general point. Since this sheaf is reflexive and the complement of $Y^\circ$ has codimension at least $2$, the section $\Theta$ extends to $Y^\nu$.

For $1\leqslant j\leqslant m$ the gradient of $G_j$ defines a homomorphism from $\mathbb{V}\otimes\mathcal{O}$ to $\mathcal{O}((e_j-1)H)$, and its composite with the homomorphism from $\widehat{T}$ vanishes, because $G_j$ vanishes on the affine cone over $Y$. On $U$ these $m$ homomorphisms are linearly independent at every point. So on $U$ their common kernel $\mathcal{B}$ is a subbundle of $\mathbb{V}\otimes\mathcal{O}$ of rank $N+1-m$, which is $r+c+1$, and its determinant is $\mathcal{O}(-(e-m)H)$, where $e=e_1+\dots+e_m$. On the intersection of $U$ and $Y^\circ$ the section $\Theta$ lies in the subsheaf $\Lambda^{r+1}\mathcal{B}\otimes\omega(r+1)$, and since the quotient by this subsheaf is torsion free on $U$, the same holds on $U$. The exterior product identifies $\Lambda^{r+1}\mathcal{B}$ with $\Lambda^c\mathcal{B}^\vee\otimes\det\mathcal{B}$, and one has $r+1-(e-m)=\iota-c$. So the restriction of $\Theta$ to $U$ corresponds to a nonzero section $\beta$ of $\Lambda^c\mathcal{B}^\vee\otimes\omega(\iota-c)$ over $U$.

Let $\mathcal{A}$ be the direct sum of the line bundles $\mathcal{O}((1-e_j)H)$ with $1\leqslant j\leqslant m$. On $U$ the gradients give an injection of $\mathcal{A}$ into $\mathbb{V}^\vee\otimes\mathcal{O}$ as a subbundle, with quotient $\mathcal{B}^\vee$. Consider the complex
\[
0\to S^c\mathcal{A}\to S^{c-1}\mathcal{A}\otimes\mathbb{V}^\vee\to\dots\to\mathcal{A}\otimes\Lambda^{c-1}\mathbb{V}^\vee\to\Lambda^c\mathbb{V}^\vee\to\Lambda^c\mathcal{B}^\vee\to 0
\]
on $U$, in which $\mathbb{V}^\vee$ stands for $\mathbb{V}^\vee\otimes\mathcal{O}$ and the last map is the natural one. The map from $S^q\mathcal{A}\otimes\Lambda^{c-q}\mathbb{V}^\vee$ to $S^{q-1}\mathcal{A}\otimes\Lambda^{c-q+1}\mathbb{V}^\vee$ sends $\alpha_1\cdots\alpha_q\otimes\gamma$ to the sum over $l$ of the elements $\alpha_1\cdots\widehat{\alpha_l}\cdots\alpha_q\otimes(\alpha_l\wedge\gamma)$. This complex is exact. Indeed, locally $\mathbb{V}^\vee\otimes\mathcal{O}$ is the direct sum of $\mathcal{A}$ and of a complement $\mathcal{D}$. The complex is then the direct sum of the identity of $\Lambda^c\mathcal{D}$ and, for $1\leqslant p\leqslant c$, of the tensor products of $\Lambda^{c-p}\mathcal{D}$ with the Koszul complexes formed by the sheaves $S^q\mathcal{A}\otimes\Lambda^{p-q}\mathcal{A}$, which are exact in characteristic zero. An exact complex of vector bundles that is bounded on both sides is locally split. So the complex remains exact after tensoring with $\omega(\iota-c)$, although $\omega$ need not be locally free. For $0\leqslant q\leqslant c$ put
\[
\mathcal{F}_q=S^q\mathcal{A}\otimes\Lambda^{c-q}\mathbb{V}^\vee\otimes\omega(\iota-c).
\]
On splitting the complex into short exact sequences, one sees that the obstructions to lifting $\beta$ to a section of $\mathcal{F}_0$ over $U$ lie in the groups $H^q(U,\mathcal{F}_q)$ with $1\leqslant q\leqslant c$. Each sheaf $\mathcal{F}_q$ is a direct sum of sheaves $\omega(b)$ with $b\leqslant\iota-c$, and so these groups vanish by \eqref{vanishU}. Hence $\beta$ is the image of a section $\widetilde{\beta}$ of $\Lambda^c\mathbb{V}^\vee\otimes\omega(\iota-c)$ over $U$. This sheaf is a direct sum of copies of $\omega(\iota-c)$, which has no nonzero section over $U$ by \eqref{vanishU} with $q=0$. Hence $\widetilde{\beta}$ and $\beta$ vanish, which is a contradiction.
\end{proof}

The proof of Lemma~\ref{lem:gauss} uses only two properties of $Y^\nu$, namely that it has klt singularities and that the class $-(K_{Y^\nu}+(\iota-c)H)$ is ample. It does not use the $\mathbb{Q}$-factoriality or the Picard number provided by Proposition~\ref{prop:mmp}. The lemma is an obstruction to vanishing built from the Gauss map. It is in the spirit of the finiteness of the Gauss map of a smooth projective variety that is not a linear subspace \cite{Zak1993}, although it does not follow from that theorem.

The occurrence of the twist $\iota-c$ in Lemma~\ref{lem:gauss} enables us to take account of a lower bound on the codimension of $Y$ in the following application.

\begin{lemma}\label{lem:codim}
Let $X\subset\mathbb{P}^N$ be an integral complete intersection defined by the vanishing of forms $G_1,\dots,G_m$ of positive degrees $e_1,\dots,e_m$, and let $\Sigma$ be the locus in $X$ where the gradients of the forms are linearly dependent. Put $\iota=N+1-(e_1+\dots+e_m)$, and let $b$ and $a$ be positive integers such that
\[
 a\geqslant\iota-b,\qquad 2a\geqslant N-m-1.
\]
Suppose that $\Sigma$ is either empty or of dimension at most $2a-N+m$, and that $X$ contains no linear subspace of dimension $a$. For every integral closed subvariety $Y$ of $X$ of positive dimension and of codimension at least $b$, the class $K_{\widetilde{Y}}+aH$ is pseudo-effective, and hence $a(Y,H)\leqslant a$.
\end{lemma}

\begin{proof}
We argue by induction on the dimension $r$ of $Y$, considering first the case in which $r\leqslant a$. If $Y$ is not a linear subspace, then $\gamma_r(Y)>0$ by Lemma~\ref{lem:adj}, and the class in question is the sum of the pseudo-effective class $K_{\widetilde{Y}}+rH$ and of the nef class $(a-r)H$. If $Y$ is a linear subspace, then the class is $a-r-1$ times the hyperplane class. Since $X$ contains no linear subspace of dimension $a$, it contains none of dimension larger than $a$, so that $r\leqslant a-1$ and the class is effective.

Now let $r\geqslant a+1$, and suppose that the assertion holds for the subvarieties of $X$ of codimension at least $b$ and dimension less than $r$. Then $r\geqslant 2$, and the hypothesis of Proposition~\ref{prop:mmp} holds for $Y$, since the integral closed subvarieties of $Y$ have codimension at least $b$ in $X$. Suppose that the class $K_{\widetilde{Y}}+aH$ is not pseudo-effective. Then the normalisation $Y^\nu$ has klt singularities, and $-(K_{Y^\nu}+aH)$ is ample. Put $c=N-m-r$, which is the codimension of $Y$ in $X$, so that $c\geqslant b$. Since $r\geqslant a+1$ and $2a\geqslant N-m-1$, one has
\[
r-c-2=2r-N+m-2\geqslant 2a-N+m\geqslant -1.
\]
Thus $c\leqslant r-1$, and if $\Sigma$ is not empty then its dimension is at most $2a-N+m$, and hence at most $r-c-2$. We may therefore apply Lemma~\ref{lem:gauss} to $Y$ with the forms $G_1,\dots,G_m$. Since $\iota-c\leqslant\iota-b\leqslant a$, the class $-(K_{Y^\nu}+(\iota-c)H)$ is the sum of the ample class $-(K_{Y^\nu}+aH)$ and the nef class $(a-\iota+c)H$. It is consequently ample, in contradiction to the conclusion of the lemma.
\end{proof}

\begin{remark}\label{rem:planes}
The hypothesis that $X$ contains no linear subspace of dimension $a$ can be removed from Lemma~\ref{lem:codim} at the cost of a weaker conclusion. Let $Y$ be an integral closed subvariety of $X$ of positive dimension and of codimension at least $b$ for which the class $K_{\widetilde{Y}}+aH$ is not pseudo-effective. Choose an integral closed subvariety $Y'$ of $Y$ of least positive dimension with the same property. Then $Y'$ has codimension at least $b$ in $X$, and the class $K_{\widetilde{V}}+aH$ is pseudo-effective for every integral closed subvariety $V$ of $Y'$ of smaller positive dimension. The proof of the lemma therefore shows that $\dim Y'\leqslant a$, and then that $Y'$ is a linear subspace of dimension $a$. Thus every such $Y$ contains a linear subspace of dimension $a$. In particular, in Theorem~\ref{thm:next} the hypothesis on linear subspaces may be omitted for those subvarieties $Y$ that contain no linear subspace of dimension $n-d$.
\end{remark}

\section{Complete intersections and hypersurfaces of low degree}\label{s:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:ci}]
The conclusion follows on taking $b=1$ and $a=\iota-1$ in Lemma~\ref{lem:codim}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:next}]
Let $G$ be the form that defines $X$. Since $d\leqslant n-2$ one has $n\geqslant 4$, and $X$ is connected \cite[Exercise~III.5.5]{Har1977} and smooth, and therefore integral. Since $X$ is smooth, the gradient of $G$ vanishes at no point of $X$. We apply Theorem~\ref{thm:ci} with $N=n$, with $m=1$ and with $G_1=G$. Then $\iota=n+1-d$ and $a=n-d$, so that $a\geqslant 2$, and the set $\Sigma$ is empty. By hypothesis $X$ contains no linear subspace of dimension $a$. Finally, one has
\[
2a-(N-m-1)=n+2-2d\geqslant 0,
\]
because $d\leqslant\lfloor n/2\rfloor+1\leqslant n/2+1$. So Theorem~\ref{thm:ci} applies, and it gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $n\geqslant 2d\geqslant 4$ one has $d\leqslant n-2$, and since $d$ is an integer one has $d\leqslant\lfloor n/2\rfloor$. By Lemma~\ref{lem:linear} with $m=1$, the linear subspaces contained in $X$ have dimension at most $\lfloor(n-1)/2\rfloor$, which is $n-1-\lfloor n/2\rfloor$, and so at most $n-d-1$. Hence $X$ contains no linear subspace of dimension $n-d$, and Theorem~\ref{thm:next} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ci}]
We may suppose that $N-m\geqslant 2$, since otherwise there is no such $Y$. Then $X$ is connected \cite[Exercise~III.5.5]{Har1977}, and since it is smooth it is integral. Since $X$ is a smooth complete intersection of dimension $N-m$, the gradients of its defining forms are linearly independent at every point of $X$, so that $\Sigma$ is empty, and $a(X,H)=\iota$ by \S\ref{s:adjoint}. Let $Y$ be a subvariety as in the statement, of codimension $b$ in $X$, and put
\[
 a=\max\bigl\{\iota-b,\ \lfloor(N-m)/2\rfloor+1\bigr\}.
\]
Then $a\geqslant\iota-b$ and $2a\geqslant N-m+1$, and by Lemma~\ref{lem:linear} the linear subspaces of $X$ have dimension at most $(N-m)/2$, which is less than $a$. So Lemma~\ref{lem:codim} gives $a(Y,H)\leqslant a$. When $2e\leqslant N+m-1$ one has $2(\iota-1)\geqslant N-m+1$, so that $\lfloor(N-m)/2\rfloor+1\leqslant\iota-1$, and hence $a(Y,H)\leqslant\iota-1$ for every such $Y$.
\end{proof}

\begin{example}\label{ex:fermat}
Let $n$ and $d$ be integers with $d\geqslant 2$, let $X$ be the Fermat hypersurface in $\mathbb{P}^n$ defined by the equation $x_0^d+x_1^d+\dots+x_n^d=0$, which is smooth, and let $\zeta$ be a number with $\zeta^d=-1$. When $n$ is odd, the equations $x_{2i+1}=\zeta x_{2i}$ with $0\leqslant i\leqslant(n-1)/2$ define a linear subspace of $X$ of dimension $(n-1)/2$. When $n$ is even, the same equations with $0\leqslant i\leqslant n/2-1$, together with the equation $x_n=0$, define a linear subspace of $X$ of dimension $n/2-1$. A linear subspace of dimension $r$ has Fujita invariant $r+1$.

(i) Let $n$ be even and $d=n/2$. Then $X$ contains a linear subspace of dimension $n/2-1$, which is $n-d-1$, and its Fujita invariant is $n-d$. So equality holds in Theorem~\ref{thm:main} for this linear subspace, as it does for every smooth hyperplane section of $X$.

(ii) Let $n\geqslant 5$ and $d=\lfloor n/2\rfloor+1$, so that $3\leqslant d\leqslant n-2$. The linear subspace $\Lambda$ of $X$ constructed above has dimension $\lfloor(n-1)/2\rfloor$, which is $n-d$, and so $a(\Lambda,H)$ is $n+1-d$, which is $a(X,H)$. For example, when $n=5$ and $d=3$ one may take $\zeta=-1$, and then $\Lambda$ is the plane on which $x_1=-x_0$ and $x_3=-x_2$ and $x_5=-x_4$. So for every $n\geqslant 5$ the hypothesis on linear subspaces in Theorem~\ref{thm:next} cannot be omitted, and the second case of Conjecture~\ref{conj:T} does not extend to every smooth hypersurface of degree $\lfloor n/2\rfloor+1$.
\end{example}

\begin{remark}\label{rem:limits}
For a hypersurface of degree $d>\lfloor n/2\rfloor+1$ the inequality $2a\geqslant N-m-1$ of Theorem~\ref{thm:ci} fails, since it reads $2(n-d)\geqslant n-2$. Beyond this range the induction no longer establishes the bound for every subvariety. A minimal counterexample could have dimension $r$ with $n-d<r<n/2$, and then its codimension $n-1-r$ is larger than $r-1$, so that Lemma~\ref{lem:gauss} does not apply to it. For general hypersurfaces of these degrees we shall exclude such counterexamples in \S\ref{sec:fu}. For arbitrary smooth hypersurfaces the additional obstructions in the first such degree are described by Theorem~\ref{fu:obstruction}.
\end{remark}

\begin{remark}\label{rem:sigma}
The induction in the proof of Lemma~\ref{lem:codim} uses Lemma~\ref{lem:gauss} only for subvarieties of dimension at least $a+1$, and the hypothesis on $\Sigma$ is needed only for these. Subvarieties of smaller dimension may meet $\Sigma$ in codimension less than $c+2$, and this happens for the complete intersections considered in \cite{DWweyl}.
\end{remark}

\section{General hypersurfaces}\label{sec:fu}

We now prove Theorem~\ref{fu:main}, including the range discussed in Remark~\ref{rem:limits}. We use the argument of Beheshti and Riedl \cite[proof of Proposition~2.1]{BR2022} for the generation of the normal sheaf by its global sections after twisting by the hyperplane class. This part of their argument applies to a morphism from an arbitrary smooth surface. We give details of the variation of the surface with the equation of the hypersurface, since we require a single open set of equations for all the surfaces of bounded degree.

\begin{lemma}\label{fu:surface}
Let $D$ and $d$ be integers with $D\geqslant 4$ and $d\geqslant 2$, let $M$ be a positive integer, and let $Z\subset\mathbb{P}^D$ be a general hypersurface of degree $d$. Suppose that an integral surface of degree at most $M$ in $Z$ has smooth normalisation $S$, and denote by $f\colon S\to Z$ the induced morphism. Put $H=f^*\mathcal{O}(1)$ and $\delta=H^2$, write $t=d-D$, and suppose that $K_S\equiv(t-\beta)H$. Then the degree $c_2(S)$ of the second Chern class of $T_S$ satisfies
\begin{equation}\label{fu:lower}
 \frac{c_2(S)}{\delta}\ \geqslant \ D(t+1)+t^2-2+\beta(D-1-t).
\end{equation}
\end{lemma}

\begin{proof}
Let $A=H^0(\mathbb{P}^D,\mathcal{O}(d))$, and let $\mathcal{Z}\subset\mathbb{P}^D\times A$ be the universal hypersurface with projection $q$ to $\mathbb{P}^D$. We first show that $T_{\mathcal{Z}}\otimes q^*\mathcal{O}(1)$ is globally generated. To see this, observe that $q$ exhibits $\mathcal{Z}$ as the total space of the vector bundle
\[
 M_d=\ker\bigl(A\otimes\mathcal{O}\longrightarrow\mathcal{O}(d)\bigr).
\]
Hence the relative tangent bundle of $\mathcal{Z}$ over $\mathbb{P}^D$ is $q^*M_d$. The sections $x_i\otimes x_jP-x_j\otimes x_iP$, in which $P$ runs through the forms of degree $d-1$, generate $M_d(1)$. Indeed, this is immediate at the point $[1:0:\cdots:0]$, and a change of coordinates gives the assertion at every other point. The quotient of $T_{\mathcal{Z}}$ by the relative tangent bundle is $q^*T_{\mathbb{P}^D}$, which is generated by infinitesimal linear transformations. These lift to sections of $T_{\mathcal{Z}}$ by the simultaneous action on points and equations, and on multiplying the lifts by linear forms we obtain the required generators modulo $q^*M_d(1)$.

In order to deal with all the morphisms $f$ at once, we observe that the integral surfaces in $\mathbb{P}^D$ of degree at most $M$ form a bounded family. Indeed, each such surface is cut out set-theoretically by forms of degree $M$. Given a point outside the surface, project to $\mathbb{P}^3$ from a general centre whose span with the point misses the surface. The restriction of the projection to the surface is finite by ampleness, and its image is a hypersurface of degree at most $M$. On pulling back the equation of this hypersurface, and multiplying if necessary by a form nonzero at the given point, we obtain a form of degree $M$ separating the point from the surface. Taking a basis of the forms of degree $M$ vanishing on the surface, we see that at most $h^0(\mathbb{P}^D,\mathcal{O}(M))$ forms suffice.

We parametrise tuples of these forms together with a form $F\in A$, and consider the common zero set of $F$ and the forms of the tuple. We claim that finitely many locally closed strata suffice to parametrise the integral surfaces so obtained, with their reduced structure, together with their normalisations. On each irreducible base we take the reduction of the total space, whose generic fibre is geometrically reduced since the characteristic is zero. On shrinking the base we obtain a flat family with geometrically reduced fibres, and we may stratify further by the dimension and geometric integrality of the fibres.

On a stratum with integral surface fibres we shrink the base again and normalise the total space. The normalisation is finite, and its generic fibre is the normalisation of the original generic fibre and is geometrically normal in characteristic zero. By generic flatness and openness for proper flat families \cite[Th\'eor\`eme~12.2.4]{EGA4}, we may shrink the base so that the fibres of the normalisation are geometrically normal and integral. The open set over which the finite map is an isomorphism meets the generic fibre in a dense open subset. After a further shrinking it meets every fibre, and so the finite map on each fibre is birational. Noetherian induction applied to the complement of each open set gives the assertion of the claim. We may now restrict attention to the smooth normalised fibres, since smoothness of the fibres is an open condition by properness and flatness.

We have thus to consider finitely many smooth families $\mathcal{S}\to B$ with morphisms $\mathcal{S}\to\mathcal{Z}$ over $\rho\colon B\to A$. By generic smoothness and Noetherian induction we may stratify once more so that each $B$ is smooth and either $\rho$ is smooth or its image is not dense in $A$. On deleting from $A$ the discriminant and the closures of all these nondense images, we obtain a nonempty open subset whose image in the projective space of equations is open.

Fix a form $F$ in this open subset and a point $b$ of $B$ above $F$, and put $S=\mathcal{S}_b$ and $Z=\mathcal{Z}_F$. Denote by $N_f$ the cokernel of the homomorphism $T_S\to f^*T_Z$ induced by the differential of $f$. Since $\rho$ is smooth at $b$, the differential $d\rho_b\colon T_b B\to T_F A$ admits a linear splitting. Let $L$ be the inverse image in $T_{\mathcal{S}}|_S$ of the constant subbundle of $T_b B\otimes\mathcal{O}_S$ given by this splitting. On writing $f$ also for the morphism from $S$ to $\mathcal{Z}$, we see that the differential of the morphism $\mathcal{S}\to\mathcal{Z}$ gives the map of exact sequences
\[
\begin{array}{ccccccccc}
0&\to&T_S&\to&L&\to&T_F A\otimes\mathcal{O}_S&\to&0\\
 &&\downarrow&&\downarrow&&\Vert\\
0&\to&f^*T_Z&\to&f^*T_{\mathcal{Z}}&\to&T_F A\otimes\mathcal{O}_S&\to&0 .
\end{array}
\]
Since the right-hand vertical map is the identity, the cokernel of the middle vertical map is $N_f$. Thus $E=N_f\otimes\mathcal{O}_S(H)$ is a quotient of the pull-back of $T_{\mathcal{Z}}\otimes q^*\mathcal{O}(1)$, and so is generated by its global sections.

The sheaf $E$ has rank $c=D-3$ and may have torsion. We show that global generation in this situation implies
\begin{equation}\label{fu:segre}
 c_1(E)^2-c_2(E)\geqslant 0.
\end{equation}
Since $f$ is birational onto its image, the differential $df$ has rank two at the general point of $S$. Moreover, the restriction of $f$ to each integral curve on $S$ is finite and separable onto its image, so that $df$ has rank at least one at the general point of the curve. Thus the fibre of $E$ has dimension $c$ outside a closed subset of dimension at most one, and dimension at most $c+1$ outside a finite set. At a fixed point where the fibre has dimension $c$, the tuples of $c+1$ sections failing to span the fibre form a set of codimension two. Where the fibre has dimension $c+1$, the corresponding codimension is one. On considering the incidence of such tuples with points of $S$, we deduce from the fibre dimension theorem that $c+1$ general sections generate $E$ off a finite set. Thus in the exact sequence
\[
 0\longrightarrow J\longrightarrow\mathcal{O}_S^{c+1}
  \longrightarrow E\longrightarrow Q\longrightarrow0
\]
associated with these sections, the sheaf $Q$ has finite length and $J$ is torsion free of rank one. The double dual $J^{**}$ is a line bundle, and $J^{**}/J$ has finite length. By the additivity of the Chern character applied to these sequences we obtain
\[
 c_1(E)^2-c_2(E)=\operatorname{length}(J^{**}/J)+\operatorname{length}(Q),
\]
which proves \eqref{fu:segre}.

Since $df$ is injective at the general point and $T_S$ is locally free, the homomorphism $T_S\to f^*T_Z$ is injective as a homomorphism of sheaves. On writing $u=t-\beta$ and applying the Euler sequence and the tangent sequence of $Z$, we therefore obtain
\begin{align*}
 c_1(N_f)&\equiv (1-\beta)H,\\
 2\operatorname{ch}_2(N_f)&=(D+1-d^2-u^2)\delta+2c_2(S).
\end{align*}
Using $2(c_1^2-c_2)=c_1^2+2\operatorname{ch}_2$ and twisting by $H$, we obtain
\[
 2(c_1(E)^2-c_2(E))=
 \bigl((D-2-\beta)^2+2D-2\beta-d^2-u^2\bigr)\delta+2c_2(S).
\]
On substituting $d=D+t$ and $u=t-\beta$ into this identity, we deduce \eqref{fu:lower} from \eqref{fu:segre}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fu:main}]
Put $a=n-d$, so that $a\geqslant 2$ by hypothesis. A general hypersurface $X$ of degree $d$ is smooth and contains no linear subspace of dimension $a$, by Lemma~\ref{lem:linear} when $d=2$ and Lemma~\ref{lem:incidence} when $d\geqslant 3$. Let $M$ be a common integral upper bound for the degrees in Lemma~\ref{fu:terminal} as $r$ runs from $2$ to $n-2$. We may require also that the general linear sections of $X$ satisfy the conclusion of Lemma~\ref{fu:surface} with this value of $M$, in each of the dimensions used below. Indeed, for a fixed linear inclusion $\mathbb{P}^D\hookrightarrow\mathbb{P}^n$ the restriction map on forms of degree $d$ is surjective. Thus for a general form on $\mathbb{P}^n$ its restriction by a general linear inclusion lies in the nonempty open set supplied by that lemma. Since only finitely many values of $D$ occur, these requirements still leave a nonempty open set of hypersurfaces $X$.

Suppose now that the conclusion of the theorem fails for $X$, and choose a counterexample $Y$ of least positive dimension $r$. Since $X$ contains no linear subspace of dimension $a$, it follows from Lemma~\ref{lem:adj} that $r\geqslant a+1$. By Proposition~\ref{prop:mmp} and Lemma~\ref{fu:terminal}, the normalisation $V$ of $Y$ has terminal singularities and $-K_V\equiv(a+\beta)H$ for some $\beta>0$. We claim that the codimension $c=n-1-r$ of $Y$ in $X$ is at least $r$. Indeed, if $c<r$, then Lemma~\ref{lem:gauss} gives a contradiction since $X$ is smooth and $\iota-c\leqslant\iota-1=a$.

We cut $V$ by the pull-backs of $r-2$ general hyperplanes, obtaining a surface $S$ which is integral by Bertini. Since $V$ is smooth in codimension two, the surface misses the singular locus of $V$ and is itself smooth by Bertini. The induced morphism $f$ from $S$ to the corresponding linear section $Z$ of $X$ is finite. Moreover, the surface $S$ meets the locus on which $V\to Y$ is an isomorphism in a dense open subset, so that $f$ is birational onto its image and $S$ is the normalisation of that image. In the notation of Lemma~\ref{fu:surface} we have
\[
 D=n-r+2=c+3,\qquad t=d-D=r-a-2\geqslant -1.
\]
Since $c\geqslant r$ and $a\geqslant 2$, it follows that $D\geqslant r+3=t+a+5\geqslant t+7$. By adjunction we have $K_S\equiv uH$ with $u=t-\beta$, and by our choice of $M$ we have $\delta=H^2|_S=H^r|_V\leqslant M$. On using $t+1\geqslant 0$ and the lower bound for $D$ in Lemma~\ref{fu:surface}, we deduce that
\begin{equation}\label{fu:bound}
 \frac{c_2(S)}{\delta}\geqslant 2t^2+8t+5+6\beta.
\end{equation}
For an upper bound we use Noether's formula $c_2(S)+K_S^2=12\chi(\mathcal{O}_S)$, which gives
\begin{equation}\label{fu:noether}
 \frac{c_2(S)}{\delta}
 \leqslant \frac{12(1+p_g(S))}{\delta}-u^2,
 \qquad p_g(S)=h^0(S,K_S).
\end{equation}
Let $C$ be the curve on $S$ cut out by a general hyperplane, so that $C$ is smooth and integral and maps birationally onto its image. By adjunction on $S$ we have $2g(C)-2=(u+1)\delta$.

Suppose first that $t=-1$, so that $2g(C)-2=-\beta\delta<0$. The curve $C$ then has genus zero and $\beta\delta=2$, whilst $p_g(S)=0$ since $u<0$. On substituting these values in \eqref{fu:bound} and \eqref{fu:noether} we obtain
\[
 -1+6\beta\leqslant 6\beta-(1+\beta)^2,
\]
which is impossible since $\beta$ is positive.

We may therefore suppose that $t\geqslant 0$, and consider first the case in which $\delta\leqslant 2$. The image of $C$ is then a line or an integral conic, so that $g(C)=0$ and $u=-1-2/\delta$. Thus $p_g(S)=0$ and $\beta\geqslant 2$, whence the lower bound in \eqref{fu:bound} is at least $17$, whereas \eqref{fu:noether} gives an upper bound of at most $12$. When $\delta\geqslant 3$ and $u<0$, the upper bound in \eqref{fu:noether} is at most $4$ and the lower bound in \eqref{fu:bound} is at least $5$.

There remains the case in which $\delta\geqslant 3$ and $u\geqslant 0$. Write $m=\lfloor u\rfloor$, and observe that for $0\leqslant i\leqslant m$ the line bundle $(K_S-iH)|_C$ has degree $(u-i)\delta$ between $0$ and $2g(C)-2$. It follows from Clifford's theorem and Riemann--Roch that this bundle has at most $1+(u-i)\delta/2$ linearly independent sections. Since $K_S-(m+1)H$ has negative intersection number with $H$, successive restriction to $C$ gives
\begin{align*}
 p_g(S)
 &\leqslant m+1+\frac{\delta}{4}(m+1)(2u-m)\\
 &\leqslant t+\frac{\delta}{4}\left(u^2+u+\tfrac14\right).
\end{align*}
Here we have used the inequality $m+1\leqslant t$, which follows from $u<t$, and the fact that $(m+1)(2u-m)$ exceeds $u^2+u$ by $(u-m)(1-u+m)\leqslant 1/4$. Substituting in \eqref{fu:noether} and recalling that $\delta\geqslant 3$, we obtain
\[
 \frac{c_2(S)}{\delta}\leqslant
 \frac{12(t+1)}{\delta}+2u^2+3u+\tfrac34
 \leqslant 2t^2+7t+\tfrac{19}{4},
\]
in contradiction to \eqref{fu:bound}. This proves the asserted inequality, and equality for a smooth hyperplane section follows by adjunction as in \S\ref{s:intro}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tanimoto}]
Let $X\subset\mathbb{P}^n_{\mathbb{C}}$ be a smooth hypersurface of degree $d$, and let $Y$ be a proper subvariety of $X$ of positive dimension, which we may suppose to be integral and closed. When $d=1$, the variety $X$ is a linear subspace of dimension $n-1$, so that $a(X,H)=n$, and $Y$ has dimension at most $n-2$. If $Y$ is a linear subspace then $a(Y,H)=\dim Y+1\leqslant n-1$, and otherwise Lemma~\ref{lem:adj} gives $a(Y,H)\leqslant\dim Y\leqslant n-2$. Thus the required strict inequality holds when $d=1$. For $d\geqslant 2$ we have $a(Y,H)\leqslant n-d<a(X,H)$ by Theorem~\ref{fu:main} in the first case of the conjecture and by Theorem~\ref{thm:main} in the second.
\end{proof}

\section{Smooth hypersurfaces of degree $\lfloor n/2\rfloor+2$}\label{sec:special}

\begin{proof}[Proof of Theorem~\ref{fu:obstruction}]
A linear subspace of dimension $a$ has Fujita invariant $a+1$, so that the presence of such a subspace precludes the asserted bound. For the varieties $Y$ in (2) and (3), we show that a general sectional curve on a resolution is smooth of genus zero. In the case of a quadric we have only to observe that a general plane section is a smooth conic. In the case of the cone, a general linear section of codimension $r-2$ projects isomorphically from the vertex onto the Veronese surface, and one further hyperplane cuts out a smooth conic on $\mathbb{P}^2$. Since an admissible projection leaves the pull-back of the hyperplane class unchanged, we may compute the intersection number on a common resolution using the complete linear system. Thus by adjunction we have
\[
 (K_{\widetilde{Y}}+(r-1)H)\cdot H^{r-1}=-2,
\]
and since $H$ is nef and $r-1=a$, the class $K_{\widetilde{Y}}+aH$ cannot be pseudo-effective.

Conversely, suppose that $X$ contains no linear subspace of dimension $a$ and that the bound fails for some $Y$. Choose such a $Y$ of least dimension, so that $\dim Y\geqslant a+1=r$ by Lemma~\ref{lem:adj}. Since $n$ is either $2r+1$ or $2r+2$, a subvariety of dimension at least $r+1$ has codimension in $X$ less than its dimension. Proposition~\ref{prop:mmp} and Lemma~\ref{lem:gauss} therefore rule out this possibility for $Y$, and we conclude that $\dim Y=r$. By Lemma~\ref{fu:terminal} the normalisation $V$ of $Y$ has terminal singularities, and $-K_V\equiv(r-1+\beta)H$ with $\beta>0$. On writing $\delta=\deg Y$, we see by adjunction that the genus $g$ of a general sectional curve on $V$ satisfies $2g-2=-\beta\delta<0$.

The successive general hyperplane sections of $V$ down to this curve are themselves terminal Fano varieties. Indeed, the sections are normal by Bertini. On restricting the discrepancy formula on a resolution to general members of the base point free system, we see that the exceptional divisors meeting these members retain positive discrepancies. The ampleness of the anticanonical divisor at each stage follows by adjunction. Thus $H^1(\mathcal{O})$ vanishes on each variety in the chain by Kawamata--Viehweg vanishing. Starting with $h^0(\mathbb{P}^1,\mathcal{O}(\delta))=\delta+1$ and using the restriction sequences for $H$, we now obtain $h^0(V,H)=\delta+r$. The complete linear system $|H|$ defines a finite morphism since $H$ is ample, and this morphism is birational onto its image since the system contains the one defining $V\to Y$. The image in $\mathbb{P}^{\delta+r-1}$ has degree $\delta$, one more than its codimension, and $Y$ is an admissible projection of it.

We now apply the classification of varieties of minimal degree due to Del Pezzo and Bertini \cite[Theorem~0.1]{EGHP2006}. The image is a linear space, a quadric, a rational normal scroll or a cone over the Veronese surface. Here we include among the scrolls the cones over rational normal scrolls. Both linear spaces and scrolls of dimension $r$ contain linear subspaces of dimension $r-1$ which project isomorphically, contrary to our hypothesis on $X$. A birational linear projection of a quadric must preserve the dimension of its span, since an image spanning a smaller space would have degree one. We are therefore left with precisely the possibilities in (2) and (3).

For the existence assertion we fix a smooth quadric $Q^r\subset L=\mathbb{P}^{r+1}\subset\mathbb{P}^n$ and take a general hypersurface of degree $d$ containing $Q$. This hypersurface is smooth outside $Q$ by Bertini, since the base locus of the system is $Q$. Along $Q$ its normal derivatives are the restrictions of an arbitrary form of degree $d-2$ and $n-r-1$ arbitrary forms of degree $d-1$. Since $n-r>r$, these forms have no common zero on $Q$ for a general choice, and so the hypersurface is smooth everywhere.

It remains to show that a general member of the system contains no linear subspace $\Lambda$ of dimension $a$. Since $\lfloor r/2\rfloor<r-1=a$, the quadric $Q$ itself contains no such subspace. When $\Lambda\subset L$, the multiples of the nonzero restriction to $\Lambda$ of the quadratic form defining $Q$ give at least $\binom{a+d-2}{a}$ independent restrictions of forms in the system. This number exceeds $2(a+1)$, the dimension of the family of such subspaces of $L$.

When $\Lambda\not\subset L$, we may choose a linear form vanishing on $L$ whose restriction to $\Lambda$ is nonzero. Its multiples give at least $\binom{a+d-1}{a}$ independent restrictions of forms in the system. Here $d=a+3$ or $a+4$, so this number exceeds the Grassmann dimension $(a+1)d$, except for equality when $a=2$ and $d=5$. The inequalities follow at $a=2$ by substitution and for $a\geqslant 3$ by Pascal's identity. In the equality case the planes for which the restrictions of the linear equations of $L$ have rank one form a proper lower-dimensional locus. On the remaining planes a second independent linear form contributes at least one further condition. Thus in every case the dimension of the incidence variety is less than that of the system, as required.
\end{proof}

\section{General complete intersections and codimension}\label{sec:fuextra}

We retain the notation $(d,p,q,P)$ introduced before Theorem~\ref{fu:asymptotic} and begin with an argument common to the proofs of Theorems~\ref{fu:two} and~\ref{fu:asymptotic}. For the former theorem we take $m=2$ and $e_2=2$, with $b=1$.

Put $a=q+1-b\geqslant 2$, and suppose that $X$ contains no linear subspace of dimension $a$. If the bound $a(Y,H)\leqslant a$ fails for some subvariety of codimension at least $b$, choose such a counterexample $Y$ of least positive dimension $r$. Then $r\geqslant a+1$ by Lemma~\ref{lem:adj}, and every integral closed subvariety of $Y$ has codimension at least $b$ in $X$. By Proposition~\ref{prop:mmp} and Lemma~\ref{fu:terminal} the normalisation $V$ of $Y$ has terminal singularities and satisfies $-K_V\equiv(a+\beta)H$ with $\beta>0$.

The codimension $c=\dim X-r$ of $Y$ in $X$ satisfies $c\geqslant b$, so that $\iota-c=q+1-c\leqslant a$. Thus $-(K_V+(\iota-c)H)$ is ample, and we deduce from Lemma~\ref{lem:gauss} that $c\geqslant r$.

As in the proof of Theorem~\ref{fu:main}, cut $V$ by the pull-backs of $r-2$ general hyperplanes to obtain a smooth surface $S$, and write
\[
 D=c+3,\quad t=r-q-2=d+p-D,\quad h=b-1,\quad
 u=t+h-\beta,\quad \delta=H^2|_S .
\]
Thus $D\geqslant r+3=t+q+5$ and $t\geqslant -b$, and by adjunction we have $K_S\equiv uH$. The corresponding linear section $Z$ of $X$ is now a complete intersection in $\mathbb{P}^{D+m-1}$. We show that in this situation the inequality corresponding to \eqref{fu:lower} is
\begin{equation}\label{fu:ciineq}
 \frac{c_2(S)}{\delta}
 \geqslant D(t+1)+t^2-2+(\beta-h)(D-1-t)-P.
\end{equation}
In the proof of Lemma~\ref{fu:surface} we replace the parameter space by the product of the spaces of defining forms, and the bundle $M_d$ by the direct sum $\bigoplus_j M_{e_j}$. The proofs of global generation and of the existence of a finite stratification then go through without change. As before, the bound for $\delta$ in Lemma~\ref{fu:terminal} permits us to work with a single open set of equations for each choice of $N$ and the degrees $e_j$. The sheaf $N_f$ has rank $c$ and first Chern class numerically equivalent to $(1+h-\beta)H$. In the expression for twice its second Chern character we have to replace $D+1-(D+t)^2$ by
\[
 D+m-\sum_j e_j^2=D+1-(D+t)^2+2P.
\]
On making these substitutions in the calculation at the end of the proof of Lemma~\ref{fu:surface}, we obtain \eqref{fu:ciineq} from \eqref{fu:segre}. The relation $2g(C)-2=(u+1)\delta$ for a general hyperplane section $C$ of $S$ and the upper bound \eqref{fu:noether} continue to hold.

\begin{proof}[Proof of Theorem~\ref{fu:two}]
In this case we have $b=1$ and $p=1$, so that $P=d-1$ and $a=q=N-d-2$. As in the proof of Lemma~\ref{lem:incidence}, the dimension of the incidence variety of $q$-planes with pairs of defining forms, less the dimension of the space of pairs of forms, is
\[
 (q+1)(d+2)-\binom{q+d}{q}-\binom{q+2}{q}.
\]
For $q=2$ this expression is $-(d-1)(d-2)/2$, and for fixed $d\geqslant 2$ it decreases strictly with $q$ by Pascal's identity. Hence a general intersection contains no $q$-plane unless $q=d=2$. In this exceptional case take coordinates $(x_0,x_1,x_2,y_0,\ldots,y_3)$ and consider the plane $y=0$. At the pair of forms $\sum_{i=0}^2 x_i y_i$ and $\sum_{i=0}^2 x_i y_{i+1}$, the differential of the restriction map with respect to the plane is
\[
 (L_0,\ldots,L_3)\longmapsto
 \left(\sum_{i=0}^2 x_i L_i,\ \sum_{i=0}^2 x_i L_{i+1}\right)
\]
where $L_0,\ldots,L_3$ are linear forms in the $x_i$. To see that this map between spaces of dimension $12$ is an isomorphism, suppose that both components vanish. The first makes the coefficient matrix of $(L_0,L_1,L_2)$ skew-symmetric, and the coefficients of the monomials $x_0^ix_1^{2-i}$ $(0\leqslant i\leqslant 2)$ in the second show that the three independent entries of this matrix are zero. The second component then reduces to $x_2L_3$, so that $L_3$ also vanishes. Thus the projection of the incidence variety to the space of pairs of forms is dominant. A general intersection in this case contains a plane, whose Fujita invariant is $3>q$.

Outside the exceptional case we may therefore take a counterexample of least dimension as at the beginning of this section. Since $D\geqslant t+7$ and $d=D+t-1$, we deduce from \eqref{fu:ciineq} that for $t\geqslant 0$ one has
\begin{equation}\label{fu:qdlower}
 c_2(S)/\delta\geqslant 2t^2+6t+6\beta.
\end{equation}
When $t=0$ we have $p_g(S)=0$, and we claim that the positive integer $\beta\delta=-K_S\cdot H$ is at least two. Indeed, if it were one, the integrality of $K_S^2=1/\delta$ would imply that $\delta=1$. Then $S$ would be the normalisation of a plane, on which $-K_S\cdot H=3$. Hence the lower bound in \eqref{fu:qdlower} is at least $12/\delta$, whereas \eqref{fu:noether} gives an upper bound of $12/\delta-\beta^2$.

When $t\geqslant 1$ and $u<0$ we have $\beta>t$, and so the lower bound in \eqref{fu:qdlower} exceeds $12$, again contradicting \eqref{fu:noether}. Suppose now that $t\geqslant 1$ and $u\geqslant 0$. Since $H|_C$ defines a birational map onto its image and $C$ has positive genus, we have $h^0(C,H)\geqslant 3$. Also $\delta\leqslant 2g(C)-2$, so that Clifford's theorem and Riemann--Roch give $\delta\geqslant 4$. If $\beta>1$, then $u<t-1$, and the calculation with Clifford's theorem in the proof of Theorem~\ref{fu:main} gives
\[
 c_2(S)/\delta\leqslant 3(t+1)+2(t-1)^2+3(t-1)+3/4,
\]
which is less than the lower bound in \eqref{fu:qdlower}. For $0<\beta\leqslant 1$, the exact sum in that calculation, with $\lfloor u\rfloor=t-1$, gives
\[
 c_2(S)/\delta\leqslant 12(t+1)/\delta+2t^2+3t-4t\beta-\beta^2 .
\]
The difference between the lower bound in \eqref{fu:qdlower} and this last upper bound is
\[
 3t+(4t+6)\beta+\beta^2-12(t+1)/\delta.
\]
By adjunction on $S$ we have $\beta\delta=(t+1)\delta-2g(C)+2$, a positive integer. Thus for $t\geqslant 2$ the difference is at least $3t-(8t+6)/\delta+\beta^2$, which is positive since $\delta\geqslant 4$. For $t=1$ the integer $\beta\delta$ is even, so that the difference is at least $3-4/\delta+\beta^2>0$.

It remains to consider the case $t=-1$, in which $r=q+1\geqslant 3$ and $d=c+1\geqslant r+1$, and the curve $C$ has genus zero. As in the proof of Theorem~\ref{fu:obstruction}, the successive general hyperplane sections of $V$ down to $C$ are terminal Fano varieties, by restriction of the discrepancy formula and adjunction. Thus $H^1(\mathcal{O})$ vanishes on each of these varieties and on $V$ by Kawamata--Viehweg vanishing, and successive restriction of $H$ gives $h^0(V,H)=r+\delta$. Since $H$ is ample and $|H|$ contains the system defining $V\to Y$, the complete linear system gives a finite birational map onto a variety of minimal degree, of which $Y$ is an admissible projection.

By the classification of varieties of minimal degree used in \S\ref{sec:special}, the image is linear, a rational normal scroll, a quadric, or a cone over the Veronese surface. The first two cases, including cones over scrolls, contain an $(r-1)$-plane which projects isomorphically, contrary to the exclusion of $q$-planes from $X$. Up to projective equivalence the other two cases have finitely many types, in ambient dimension at most $r+3$. All their projections to $\mathbb{P}^N$ therefore have at most $(r+4)(N+1)-1$ parameters.

For a nonlinear integral $r$-fold, forms of degree $j$ vanishing on it have codimension at least
$B_j=\binom{r+j}{r}+\binom{r+j-1}{r}$. Indeed, take $r+1$ linear forms giving a finite projection to $\mathbb{P}^r$ and another independent linear form $x$ in its coordinate ring. The element $x$ is integral over the polynomial subring generated by the first $r+1$ forms. Since this subring is integrally closed and does not contain $x$, its field of fractions cannot contain $x$ either. Thus the degree-$j$ polynomials in the first forms and the products of $x$ with their degree-$(j-1)$ polynomials are linearly independent. In the present case we have $N=r+d+1$, and we claim that
\[
 B_d+B_2>(r+4)(r+d+2)-1\qquad(r\geqslant 3,\ d\geqslant 4).
\]
For $(r,d)=(3,4)$ this inequality reads $69>62$. When $d=4$, Pascal's identity shows that the left side increases with $r$ faster than the right side. For fixed $r$ the increment of the left side on replacing $d$ by $d+1$ is at least $\binom{r+d}{r-1}>r+4$. Thus each of the projections under consideration imposes more independent conditions on the two forms than there are parameters for the projection. The general intersection therefore contains none of these projections, and this completes the proof.
\end{proof}

\subsection*{A stronger estimate when the sectional genus is large}
For the proof of Theorem~\ref{fu:asymptotic} we require a stronger upper bound for $c_2(S)$ when $u$ is large. We shall show that uniformly for $u\geqslant 0$ one has
\begin{equation}\label{fu:strongupper}
 \frac{c_2(S)}{\delta}\leqslant \frac74 u^2+O(u+1).
\end{equation}
Write $U=u+1$, and let $j$ be an integer with $1\leqslant j\leqslant U/2$. The complete linear system of $jH|_C$ gives a birational map onto its image, since it contains the products of $j$ hyperplane sections. Castelnuovo's genus bound for a nondegenerate integral curve of degree $l$ in $\mathbb{P}^s$ gives $g\leqslant (l-1)^2/(2(s-1))$ for its normalisation when $s\geqslant 2$ \cite[Chapter~III, (16.1)]{Fuj1990}. As $C$ has positive genus this applies with $s=h^0(C,jH)-1$, and yields
\[
 h^0(C,jH)\leqslant 2+\frac{(j\delta-1)^2}{2g(C)}
 \leqslant 2+\frac{j^2\delta}{U}.
\]
By adjunction the term with $i=j-1$ in the sum of the dimensions of the spaces of sections used in the proof of Theorem~\ref{fu:main} is $h^0(C,K_C-jH)$. On applying Riemann--Roch and the last inequality we improve the upper bound supplied by Clifford's theorem for this term by at least $\delta(j/2-j^2/U)-1$. Summing over $1\leqslant j\leqslant U/2$, we obtain a saving of $\delta U^2/48+O(\delta U)$ in the upper bound for the whole sum. Since the original upper bound was at most $\delta U^2/4+O(\delta U)$, it follows that
\[
 p_g(S)\leqslant \frac{11}{48}\delta U^2+O(\delta U).
\]
On substituting in \eqref{fu:noether} and recalling that $U=u+1$, we obtain \eqref{fu:strongupper}.

\begin{proof}[Proof of Theorem~\ref{fu:asymptotic}]
First there are no $a$-planes for $N$ sufficiently large in terms of $b$ and $p$. In fact a degree-$d$ equation alone suffices. To see this, note that $\min\{a,d\}\geqslant 2$ and $N-a=d+O_{b,p}(1)$, and that
$\binom{d+a}{a}/((a+1)d)$ tends to infinity with $d+a$. Indeed, the ratio is increasing in each variable, as follows by taking successive quotients, and tends to infinity with either variable when the other is equal to two.

We may now apply the argument at the beginning of this section to a counterexample of least dimension. In \eqref{fu:ciineq} we use $P\leqslant p(D+t)$ and omit the positive term $\beta(D-1-t)$. The coefficient of $D$ in the resulting lower bound is $t+1-h-p$, which is positive for $t$ sufficiently large in terms of $b$ and $p$. The inequality $D\geqslant t+7$ therefore gives
\[
 c_2(S)/\delta\geqslant 2t^2-O_{b,p}(t+1).
\]
For $u<0$ the upper bound is at most $12$ by \eqref{fu:noether}. For $u\geqslant 0$ it is at most $(7/4)t^2+O_b(t+1)$ by \eqref{fu:strongupper}, since $u<t+h$. It follows that $-b\leqslant t\leqslant T_{b,p}$ for some constant $T_{b,p}$.

We next obtain a bound $M$ for the degree of $Y$ depending only on $b$ and $p$, even when $q$ is allowed to grow. We cut $V$ by the pull-backs of $a-1$ general hyperplanes. By adjunction, as in \S\ref{sec:special}, we obtain a terminal Fano variety $W$ of dimension $r-a+1=t+b+2$, with $-K_W\equiv(1+\beta)H$. Since the dimension of $W$ is now bounded in terms of $b$ and $p$, Birkar's bound for anticanonical volumes gives $\deg Y=H^{\dim W}|_W\leqslant M$, as in Lemma~\ref{fu:terminal}.

It remains to exclude these subvarieties by a count of parameters. An integral $r$-fold of degree at most $M$ spans a space of dimension at most $r+M-1$, by the elementary degree bound for nondegenerate varieties. The number of parameters for the span and the subvariety is
\[
 O_M\bigl((r+1)N+(r+1)^{2M}\bigr).
\]
Indeed, in its span the subvariety is cut out set-theoretically by forms of degree $M$, by the projection argument in Lemma~\ref{fu:surface} with $\mathbb{P}^{r+1}$ as target. When the subvariety is linear, the choice of the span already determines it. Otherwise we have also to choose a subspace of the space of equations, which has dimension $O_M((r+1)^M)$, and we may stratify the resulting parameter space as in that lemma. Each subvariety imposes at least $\binom{d+r}{r}$ independent conditions on degree-$d$ forms by projection to $\mathbb{P}^r$. To see that this number exceeds our bound for the number of parameters when $N$ is large, recall that $r\geqslant 3$, that $d\geqslant r-O_{b,p}(1)$ and that $N=d+r+O_{b,p}(1)$. For bounded $r$ the assertion follows on letting $d$ tend to infinity. When $r$ grows, the ratio $\binom{d+r}{r}/d$ is increasing in $d$ and already grows exponentially in $r$ at $d=\lfloor r/2\rfloor$. Thus a general first equation excludes all the remaining candidates.

To obtain the last assertion we apply the first part of the theorem for the finitely many integers $1\leqslant b\leqslant q-1$. For each $Y$ we then take $b=\min\{\operatorname{codim}_X Y,q-1\}$.
\end{proof}

\subsection*{Statement on the use of artificial intelligence}
The second author used Claude \mbox{(Anthropic)} to prepare the earlier version of this paper. At his suggestion, Claude worked out the proofs and wrote the text, and earlier versions were revised in the light of referee reports generated by Gemini, Claude Opus~5.5 and ChatGPT Astra. The authors came across the original results as a consequence of investigations on Weyl sums reported in \cite{DWweyl}. Although the subject of the paper does not lie within their core interests, the authors commissioned the writing of this manuscript as a service to the community. The authors confirmed that the arguments of the proofs in the earlier version appeared to be correct. ChatGPT (OpenAI) contributed further results and proofs in a later revision and assisted with the writing, and Claude reviewed and edited the text and added some refinements. The paper has not undergone formal verification.

\bibliographystyle{amsbracket}

\begin{thebibliography}{24}

\bibitem{BM1990}
V. V. Batyrev and Yu. I. Manin, \emph{Sur le nombre des points rationnels de hauteur born\'e des vari\'et\'es alg\'ebriques}, Math. Ann. \textbf{286} (1990), 27--43.

\bibitem{BR2022}
R. Beheshti and E. Riedl, \emph{Restrictions on rational surfaces lying in very general hypersurfaces}, Forum Math. Sigma \textbf{10} (2022), e71.

\bibitem{Bir2021}
C. Birkar, \emph{Singularities of linear systems and boundedness of Fano varieties}, Ann. of Math. (2) \textbf{193} (2021), 347--405.

\bibitem{BCHM2010}
C. Birkar, P. Cascini, C. D. Hacon and J. McKernan, \emph{Existence of minimal models for varieties of log general type}, J. Amer. Math. Soc. \textbf{23} (2010), 405--468.

\bibitem{DWweyl}
M. Davidson and T. D. Wooley, \emph{Bombieri--Lang and Weyl's inequality}, preprint, version of 15~\mbox{December} 2026, hexagon:2612.02178v2, \mbox{\url{https://hexagonmath.org/2612.02178v2}}.

\bibitem{DWfrac}
M. Davidson and T. D. Wooley, \emph{Bombieri--Lang and small fractional parts of $\alpha n^k$}, preprint, 15~\mbox{December} 2026, hexagon:2612.02184v1, \mbox{\url{https://hexagonmath.org/2612.02184v1}}.

\bibitem{EGHP2006}
D. Eisenbud, M. Green, K. Hulek and S. Popescu, \emph{Small schemes and varieties of minimal degree}, Amer. J. Math. \textbf{128} (2006), 1363--1389.

\bibitem{Fuj1990}
T. Fujita, \emph{Classification theories of polarized varieties}, London Math. Soc. Lecture Note Ser. \textbf{155}, Cambridge University Press, Cambridge, 1990.

\bibitem{EGA4}
A. Grothendieck, \emph{\'El\'ements de g\'eom\'etrie alg\'ebrique. IV. \'Etude locale des sch\'emas et des morphismes de sch\'emas. III}, Inst. Hautes \'Etudes Sci. Publ. Math. \textbf{28} (1966), 5--255.

\bibitem{HJ2017}
C. D. Hacon and C. Jiang, \emph{On Fujita invariants of subvarieties of a uniruled variety}, Algebr. Geom. \textbf{4} (2017), 304--310.

\bibitem{Har1967}
R. Hartshorne, \emph{Local cohomology}, Lecture Notes in Math. \textbf{41}, Springer, Berlin, 1967.

\bibitem{Har1977}
R. Hartshorne, \emph{Algebraic geometry}, Grad. Texts in Math. \textbf{52}, Springer, New York, 1977.

\bibitem{HL2024}
M. Hase-Liu, \emph{A higher genus circle method and an application to geometric Manin's conjecture}, Algebra Number Theory, to appear; arXiv:2402.10498v3, version of 19 November 2025.

\bibitem{HL2025}
M. Hase-Liu, \emph{A converse to geometric Manin's conjecture for general low degree hypersurfaces and Poincar\'e duality}, preprint, arXiv:2501.12506v2, version of 9 February 2026.

\bibitem{Jou1983}
J.-P. Jouanolou, \emph{Th\'eor\`emes de Bertini et applications}, Progr. Math. \textbf{42}, Birkh\"auser, Boston, 1983.

\bibitem{JLR2026}
E. Jovinelly, B. Lehmann and E. Riedl, \emph{Finding large families of rational curves through Bend-and-Break}, preprint, arXiv:2608.27696v1, August 2026.

\bibitem{KMM1987}
Y. Kawamata, K. Matsuda and K. Matsuki, \emph{Introduction to the minimal model problem}, in: Algebraic geometry, Sendai, 1985, Adv. Stud. Pure Math. \textbf{10}, North-Holland, Amsterdam, 1987, pp. 283--360.

\bibitem{Kol2013}
J. Koll\'ar, with the collaboration of S. Kov\'acs, \emph{Singularities of the minimal model program}, Cambridge Tracts in Math. \textbf{200}, Cambridge University Press, Cambridge, 2013.

\bibitem{KM1998}
J. Koll\'ar and S. Mori, with the collaboration of C. H. Clemens and A. Corti, \emph{Birational geometry of algebraic varieties}, Cambridge Tracts in Math. \textbf{134}, Cambridge University Press, Cambridge, 1998.

\bibitem{Laz2004}
R. Lazarsfeld, \emph{Positivity in algebraic geometry. I}, Ergeb. Math. Grenzgeb. (3) \textbf{48}, Springer, Berlin,~2004.

\bibitem{LT2017}
B. Lehmann and S. Tanimoto, \emph{On the geometry of thin exceptional sets in Manin's conjecture}, Duke Math. J. \textbf{166} (2017), 2815--2869.

\bibitem{LT2019}
B. Lehmann and S. Tanimoto, \emph{Geometric Manin's conjecture and rational curves}, Compos. Math. \textbf{155} (2019), 833--862.

\bibitem{LTT2018}
B. Lehmann, S. Tanimoto and Y. Tschinkel, \emph{Balanced line bundles on Fano varieties}, J. Reine Angew. Math. \textbf{743} (2018), 91--131.

\bibitem{Tan2026}
S. Tanimoto, \emph{Birational geometry and Manin's conjecture}, Cambridge Tracts in Math. \textbf{237}, Cambridge University Press, Cambridge, 2026.

\bibitem{Zak1993}
F. L. Zak, \emph{Tangents and secants of algebraic varieties}, Transl. Math. Monogr. \textbf{127}, Amer. Math. Soc., Providence, RI, 1993.

\end{thebibliography}

\end{document}